\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=0.91in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,longtable,array,enumitem}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksdepth=3,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Semisimple symmetric tensor categories of moderate growth in positive characteristic},
pdfauthor={Contributors: Andrew Riesen},
pdfsubject={Equivariant presentations and linearly reductive Lie algebras},
pdfkeywords={Verlinde category, linearly reductive Lie algebras, classification}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\g}{\mathfrak g}
\newcommand{\s}{\mathfrak s}
\newcommand{\lh}{\mathfrak h}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\Ver}{\operatorname{Ver}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}

\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\FPdim}{\operatorname{FPdim}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\CE}{\mathrm{CE}}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf1}

\newcommand{\gr}{\operatorname{gr}}

\newcommand{\slie}{\mathfrak{sl}}
\newcommand{\so}{\mathfrak{so}}

\newcommand{\SL}{\operatorname{SL}}

\newcommand{\proofstep}[1]{\par\smallskip\noindent{\normalfont\itshape #1}\enspace\ignorespaces}
\setlist{itemsep=2pt,topsep=4pt}

\allowdisplaybreaks[1]
\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\title[Semisimple symmetric tensor categories]{Semisimple symmetric tensor categories of moderate growth in positive characteristic}
\author{\NoCaseChange{Contributors: Andrew Riesen}}
\date{}
\begin{document}
\begin{abstract}
We classify semisimple symmetric tensor categories of moderate growth
over an algebraically closed field of positive characteristic.
For categories with a tensor generator, we use the Harish--Chandra
pair of the reconstructed group to reduce the problem to classifying
simple linearly reductive Lie algebras in the Verlinde category.
We prove that these are precisely the nonzero principal images
and, in characteristic $29$, Newton's subregular example.
Every isomorphism class on this list is necessary even for
symmetric fusion categories. Invariant polynomials give a canonical
involution. We use its eigenspaces to recognize the classical
series by descent and the exceptional algebras by their first
brackets. Compatible finite stages then remove the generation
hypothesis.
\end{abstract}
\maketitle
\markboth{Semisimple symmetric tensor categories}{Semisimple symmetric tensor categories}

\section{Introduction}\label{cat:main}
Fix an algebraically closed field $k$ of characteristic $p>0$.
Which semisimple symmetric tensor categories over $k$ have moderate
growth? The answer uses a single list of building blocks. Each
entry names a Lie algebra and a category of its modules.
Theorem~\ref{cat:theorem} describes how the categories fit together.
Theorem~\ref{thm:globalclassification} states that the Lie algebras
exhaust the simple possibilities.

\proofstep{Setting.}
Our categories are essentially small, $k$-linear, abelian, rigid and
symmetric, with simple tensor unit $\one$, finite-dimensional morphism
spaces and objects of finite length. Such categories are called
\emph{pre-Tannakian}. We write $\ell(X)$ for length.
Growth is \emph{moderate} if for each $X$ there is a constant $c_X$
such that $\ell(X^{\otimes n})\le c_X^n$ for all $n\ge1$.
A \emph{tensor generator} is an object $X$ whose tensor words in
$X,X^*$ generate under finite sums and subquotients. A semisimple
category with finitely many simple isomorphism classes is called
fusion. Tensor functors are exact, $k$-linear and symmetric.

The \emph{Verlinde category} $\Ver_p$ is the semisimplification of
$\Rep_k(\mathbb Z/p)$, obtained by quotienting out negligible
morphisms. Its simples $L_i$, $1\le i<p$, are the images of the
indecomposables of dimension $i$. Thus $L_1=\one$. The odd labels
span the even subcategory $\D=\Ver_p^+$.

\proofstep{Why a Lie algebra appears.}
Let $\C$ be semisimple of moderate growth with a tensor generator. A fiber
functor $\C\to\Ver_p$ reconstructs an affine group $G$ in $\Ver_p$.
For $p\ge5$ its Harish--Chandra pair consists of an ordinary group
scheme $K$ and a Lie algebra on which $K$ acts. As an object this
algebra splits into its copies of the unit and the remaining summands,
\[
 \operatorname{Lie}G=\operatorname{Lie}K\oplus\mathfrak a,\qquad
 \Hom(\one,\mathfrak a)=0.
\]
Why is $\mathfrak a$ closed under brackets? Why should \emph{all}
its finite modules be semisimple when $\C$ sees only representations
satisfying a compatibility condition?

Lemma~\ref{cat:hcp} answers both questions with one splitting.
In the full representation category we split the augmentation of
an induced module. The section first gives a Lie retraction onto
$\operatorname{Lie}K$. After the two ideals have been separated, the
same module is the regular module of the enveloping algebra of
$\mathfrak a$. Its section gives semisimplicity for all finite
$\mathfrak a$-modules. We call this property \emph{linear reductivity}.
\subsection{One list of factors}\label{sec:factorlist}
A Lie algebra here is an object $\g$ with a skew bracket
$\g\otimes\g\to\g$ satisfying
Jacobi and the Poincar\'e--Birkhoff--Witt property (PBW). This means
that the symmetric algebra $S\g$ maps isomorphically to the associated
graded algebra of the universal enveloping algebra $U(\g)$.
An \emph{operadic} Lie algebra need only satisfy skew symmetry and
Jacobi. Modules are finite objects with an action satisfying the
bracket identity.

For $p\ge5$ put $\s=\slie(L_2)=L_3$, the Lie algebra of trace-zero
endomorphisms of $L_2$. In the tilting realization of $\Ver_p$,
the usual $\slie_2$-action on binary forms of degree $i-1$ induces
an $\s$-action on $L_i$. This gives a canonical action on every
object of $\D$. A Lie map $\s\to\g$ whose adjoint action
is this canonical action is called an \emph{anchor}.
A $\g$-module in $\D$ is \emph{based} if its restriction along the
anchor is the canonical action on its underlying object. We denote
the category of such modules by $\mathcal B(\g)$. The point of
this condition is that the action of the anchor carries no new
information once the underlying object is known.

For $p=2,3$ set $\mathcal I_p=\varnothing$. For $p\ge5$ the
index set $\mathcal I_p$ consists of the types below, with empty
ranges omitted, and one extra symbol $*$ if $p=29$.
\begin{center}
\begin{tabular}{@{}ll@{\qquad\qquad}ll@{}}
\toprule
Type & Ranks & Type & Primes\\
\midrule
$A_r$ & $1\le r\le (p-3)/2$ & $G_2,E_6$ & $p\ge17$\\
$B_r$ & $2\le r\le \lfloor(p-1)/4\rfloor$ & $F_4,E_7$ & $p\ge23$\\
$C_r$ & $3\le r\le \lfloor(p-3)/4\rfloor$ & $E_8$ & $p\ge37$\\
$D_r$ & $4\le r\le (p-1)/2$ & &\\
\bottomrule
\end{tabular}
\end{center}
Every index $Q$ gives a Lie algebra $\mathfrak b_Q$ and a category
$\mathcal B_Q$. For a root system $Q$ let $G_Q$ be the simply
connected simple group of that type. Restrict its adjoint Lie
algebra along a principal $\SL_2$ and semisimplify. Denote the
resulting \emph{principal image} by $\g_p(Q)$. Write
$\Ver_p^+(G_Q)$ for the subcategory of the semisimplified tilting
category spanned by the simples with highest weight in the root
lattice. We take
\[
 \mathfrak b_Q=\g_p(Q),\qquad \mathcal B_Q=\Ver_p^+(G_Q).
\]
At $29$ take Newton's subregular $E_8(a_1)$ algebra
$\mathfrak b_*=\mathcal N_{29}$ on $L_3\oplus L_{15}\oplus L_{27}$
and put $\mathcal B_*=\mathcal B(\mathcal N_{29})$
\cite[Theorem~3.7(5) and Remark~3.8]{Newton}. The based module
description also holds for every principal index by
Proposition~\ref{cons:principalallmodules}.

To state the categorical result, write $\mathrm{Vec}_\Lambda$ for
finite-dimensional vector spaces graded by an abelian group
$\Lambda$, with ordinary symmetry. Write $\boxtimes$ for the
Deligne tensor product. Given an action of a group $\Gamma$ on
$\mathcal P$ by symmetric tensor autoequivalences with coherent
composition maps, the \emph{equivariantization} $\mathcal P^\Gamma$
consists of objects with isomorphisms from their translates satisfying
the composition law.
\begin{mainthm}[Categorical classification]\label{cat:theorem}
The semisimple symmetric tensor categories of moderate growth
with a tensor generator are exactly the categories obtained from
\begin{equation}\label{cat:formula}
   \mathcal P^\Gamma,\qquad
   \mathcal P=\mathrm{Vec}_{\Lambda}\boxtimes
    \left(\mathop{\boxtimes}_{Q\in\mathcal I_p}\mathcal B_Q^{\boxtimes n_Q}\right)
\end{equation}
by an optional change of symmetry. Here $\Lambda$ is finitely
generated and every torsion element has $p$-power order.
The multiplicities $n_Q$ are nonnegative integers and $\Gamma$ is
finite of order prime to $p$. On $\mathcal P^\Gamma$ a tensor grading
by $\mathbb Z/2$ may multiply the symmetry in degrees $a,b$ by
$(-1)^{ab}$.
\end{mainthm}
This is a presentation up to equivalence. No uniqueness of the
presentation is asserted. Without a generator the statement holds
locally on finite sets of objects. We give a single compatible
presentation in Section~\ref{cat:global-section}.

\begin{mainthm}[Lie classification]\label{thm:globalclassification}
Every finite linearly reductive Lie algebra in $\Ver_p$ is a direct sum
of members of $(\mathfrak b_Q)_{Q\in\mathcal I_p}$, uniquely up to
permutation and isomorphism. These representatives are nonabelian
simple and pairwise nonisomorphic. All their finite direct sums are
linearly reductive. In particular only zero occurs at $2$ and $3$.
For $p\ge5$ the assertion holds also for operadic Lie algebras.
\end{mainthm}
\proofstep{Example.}
At $p=5$ the sole factor is $A_1$, with Lie algebra $\s$. Its
based action is prescribed, so $\mathcal B_{A_1}=\D$.
Here $\D$ has simples $\one,L_3$ and
$L_3^{\otimes2}=\one\oplus L_3$. Thus one starts with
$\mathrm{Vec}_\Lambda\boxtimes\D^{\boxtimes n}$, takes equivariant
objects and only then chooses the sign.

\subsection{Scope and antecedents}
In the proof of Theorem~\ref{cat:theorem} we use
Theorem~\ref{thm:globalclassification} only to show that every
simple factor occurs in our list.
The reduction in Section~\ref{cat:recon} and both
constructions of examples are independent of exhaustion.

We use the fiber functor of Coulembier, Etingof and Ostrik
\cite[Theorem~7.13]{CEOFrob} and Venkatesh's Harish--Chandra
equivalences \cite[Corollaries~7.17 and~8.11]{VenkateshHC}.
At $2,3$ one recovers the ordinary and super cases
\cite[\S8]{CEOFrob}. At $5,7,11,13$ we recover the Lie lists and
the formulation with sign after equivariantization in Angiono, Czenky, Etingof, Ostrik,
Plavnik and Sanmarco \cite[Corollary~4.30 and Theorem~7.2]{ACEOPSVer},
who credit
Etingof, Kannan and Ostrik with the earlier categorical result at $5$
\cite[Remark~7.4]{ACEOPSVer}. We follow their reduction and give
a direct splitting argument. Coulembier, Etingof and Newton identify
the principal based categories and their coincidences
\cite[Theorem~3.3.2 and Proposition~4.3.2]{CEN}.
Newton classifies subalgebras of principal images and simple based
brackets of lengths two and three \cite[Theorems~3.7, 4.7, 5.1]{Newton}.
His example at $29$ enlarges the list with Coxeter number $h_Q<p$ in
\cite[Conjecture~4.1]{CEO}.

\subsection{How to recognize a simple factor}\label{sec:proofmap}
For $p\ge5$ a nonzero simple linearly reductive Lie algebra $\g$
has a unique anchor, and its underlying object contains exactly
one copy of $L_3$. Write $m_i$ for the multiplicity of $L_i$.
We have to determine both the other multiplicities and the bracket.
Sections~\ref{cons:invariants} and~\ref{sec:canonical-involution}
recover the multiplicity spaces from invariant polynomials.
Commuting gradients force the sign $(-1)^{(i+1)/2}$ on $L_i$ to define a Lie
involution. This replaces a grading by lower and upper halves
of the label range, which need not hold even in type $A_3$ at $13$
\cite[Theorem~4.6 and Remark~4.10]{ACEOPSVer}. Now one can start
with a single constituent, determine the subalgebra it generates
and test what can be added to it. For $p\ge41$ take the first
applicable row.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Condition & Possible types & Argument\\
\midrule
$m_5+m_7>0$ & $A,B,C,D$ & Descent from the highest weight
  (\S\ref{cons:classical})\\
$m_{11}>0$ & $G_2,F_4,E_6,E_7$ & Increasing paths
  (\S\ref{cons:exceptional})\\
$m_{15}>0$ & $E_8$ & First brackets and increasing paths
  (\S\S\ref{cons:exceptional}--\ref{cons:residual})\\
All four absent & $A_1,D_{(p-1)/2}$ & Adjoint traces
  (\S\ref{cons:residual})\\
\bottomrule
\end{tabular}
\end{center}
The last row illustrates why we need invariants. When the indicated
labels are absent there is no small generator to start from.
Leaving two arguments free in polarized traces of degrees six
and eight instead gives eigenvalue restrictions. For smaller
primes, folding the weights at the boundary of the fusion rules
changes the table (\S\ref{sec:boundaryguide}).
Section~\ref{cons:completion} assembles the cases and returns to
$\C$. The last two sections treat arbitrary categories and the
bounds on dimension and growth.

\subsection*{AI disclosure}
The contributors directed the project and guided revisions to the
exposition. Generative AI developed the proofs and drafted
the manuscript. AI agents explored alternative arguments and reviewed
successive drafts for gaps. The proof that the list in
Theorem~\ref{thm:globalclassification} is exhaustive for $p\ge17$
still awaits independent human verification.

\section{The Harish--Chandra reduction}\label{cat:recon}

The category $\C$ imposes a compatibility condition on the action
of its group. We shall temporarily forget this condition in order
to induce a module, and restore it when we recover the factors of
$\C$. The two equivalences in \eqref{cat:tannaka} make both passages
precise.

\proofstep{Reconstruction.}
For a target tensor category $\mathcal T$ as in the introduction,
let $\pi(\mathcal T)$ be its internal fundamental group, the affine
group of tensor automorphisms of the identity functor. In particular
each object carries a canonical $\pi(\mathcal T)$-action. An affine
group $H$ in $\mathcal T$ is represented by a commutative Hopf
algebra $\mathcal O(H)$ in the ind-completion of $\mathcal T$.
A \emph{constraint} on $H$ is a map
$\eta:\pi(\mathcal T)\to H$ whose conjugation induces the canonical
action on $\mathcal O(H)$. Write $\mathcal A_{\mathcal T}(H,\eta)$
for the \emph{compatible} representations, those restricting along $\eta$ to the canonical
action on their underlying objects. A tensor functor $F:\C\to\mathcal T$
reconstructs $H=\Aut^\otimes(F)$ with its induced constraint.
Here and for the identity functor, tensor automorphisms are taken
after extension to each commutative algebra in $\operatorname{Ind}(\mathcal T)$.
We have
\begin{equation}\label{cat:tannaka}
 \C\simeq\mathcal A_{\mathcal T}(H,\eta),\qquad
 \C\boxtimes\mathcal T\simeq\Rep_{\mathcal T}(H)
\end{equation}
by \cite[Theorem~4.2.1 and Lemma~4.2.3]{CEOInc}.
The second functor gives \emph{all} finite representations by sending
$X\boxtimes Y$ to $F(X)\otimes Y$ with action on the first factor.
Conversely the compatible forgetful functor reconstructs $(H,\eta)$.

\begin{lemma}\label{cat:product}
For finitely many constrained groups with semisimple compatible
categories, tensoring the underlying objects gives
\[
 \mathop{\boxtimes}_j\mathcal A_{\mathcal T}(H_j,\eta_j)
 \simeq\mathcal A_{\mathcal T}\Bigl(\prod_j H_j,(\eta_j)_j\Bigr).
\]
\end{lemma}
\begin{proof}
Over any commutative base algebra in $\operatorname{Ind}(\mathcal T)$ a tensor automorphism of the
product functor restricts to one on each factor. Conversely tensor
these automorphisms over the base on external products. This is
natural since their morphism spaces are tensor products, extends
by additivity since external simples span, and is monoidal by symmetry.
Thus the reconstructed group is the product. Its constraint projects
to each $\eta_j$, so only the diagonal action must be canonical.
\end{proof}

Recall that $\D=\Ver_p^+$ is spanned by the odd-indexed simples, so
$\D=\mathrm{Vec}$ at $2,3$. For odd $p$ we have
$\Ver_p=\D\boxtimes\mathrm{sVec}$, with the super vector space factor
generated by the odd line
$\eps=L_{p-1}$, and $\pi(\Ver_p)=\pi(\D)\times\mathbb Z/2$.
For $p\ge5$ and a Lie algebra $\mathfrak b$ without a unit summand,
write $\exp(\mathfrak b)=\operatorname{Spec}U(\mathfrak b)^*$,
a finite group with trivial classical subgroup, meaning that
it has only the identity over every ordinary commutative $k$-algebra.
The full enveloping algebra is finite by PBW and finiteness of
$S(\mathfrak b)$ \cite[Lemma~2.20, Example~7.19 and
Theorem~7.21]{VenkateshHC}. Maps out of $\exp(\mathfrak b)$ are
determined by their differential, as pairing the coordinate map
against $U(\mathfrak b)$ reduces to its generators $\mathfrak b$.

For $p\ge5$ we have $\pi(\D)=\exp(\s)$ for $\s=\slie(L_2)=L_3$
\cite[\S2.8]{Newton}. Indeed $L_3$ generates $\D$ by fusion.
Over any ordinary commutative algebra a tensor automorphism acts
on $L_3$ by a scalar,
necessarily one by the bracket. Thus the classical subgroup is
trivial. The Lie algebra acts faithfully on $L_3$, preserving its
symmetric form, so embeds in the Lie algebra of skew endomorphisms
$\so(L_3)=\bigwedge^2L_3\simeq L_3$.
Conversely the canonical $\slie_2$-actions on tilting modules induce
a tensor derivation by $\s$, nonzero on $L_3$. This identifies the
Lie algebra and proves the formula by \cite[Theorem~7.21]{VenkateshHC}.

Consequently the anchor condition on a Lie algebra $\mathfrak b$
translates into the constraint on $\exp(\mathfrak b)$.
The next lemma makes precise why based modules are the
categorical factors even though linear reductivity concerns
every module.

\begin{lemma}\label{cat:based}
For any such anchored algebra without a unit summand,
\[
 \Rep_{\Ver_p}(\mathfrak b)\simeq
 \mathcal B(\mathfrak b)\boxtimes\Ver_p .
\]
Thus semisimplicity of based modules is equivalent to linear
reductivity of $\mathfrak b$. In that case $\mathcal B(\mathfrak b)$ is fusion.
\end{lemma}
\begin{proof}
The anchor exponentiates to a constraint since its adjoint action
is canonical on the generators of $U(\mathfrak b)$, hence on the
Hopf algebra and its dual. Representations of $\exp(\mathfrak b)$
are modules over $U(\mathfrak b)$ by duality. Compatibility is basedness,
as $\s$ generates $U(\s)$. Apply \eqref{cat:tannaka} in $\D$,
then add the factor $\mathrm{sVec}$ since the action preserves parity.
Every simple module is a quotient of $U(\mathfrak b)\otimes L_i$
for some $i$ by adjunction, and compatible modules are closed under
subquotients. This gives finiteness.
\end{proof}

\subsection{The Harish--Chandra pair}\label{cat:groups}

For an internal group $G$ write $G_{\mathrm{cl}}$ for its
classical subgroup, obtained by evaluating on ordinary commutative
$k$-algebras, and $G^\circ$ for the identity component.
A group is linearly reductive if its category of finite
representations is semisimple. We give a direct proof of the
splitting used in \cite[Theorem~5.2, Lemma~6.7 and Proposition~6.8]{ACEOPSVer}.

\begin{lemma}\label{cat:hcp}
Suppose $p\ge5$ and $G$ is of finite type in $\Ver_p$ with
semisimple full representation category. Write $K=G_{\mathrm{cl}}$
for its ordinary subgroup and
$\g=\operatorname{Lie}(G)=\mathfrak t\oplus\mathfrak a$ for the
unit isotypic component $\mathfrak t=\operatorname{Lie}(K)$ and
its complement. Then $K$ is linearly reductive, $\mathfrak a$
is a linearly reductive Lie ideal, and
\begin{equation}\label{cat:split}
 G=\exp(\mathfrak a)\rtimes K,\qquad
 G^\circ=\exp(\mathfrak a)\times K^\circ .
\end{equation}
\end{lemma}
\begin{proof}
By \cite[Corollaries~7.17 and~8.11]{VenkateshHC}, $G$ is determined
by $K,\g$ and the adjoint action of $K$. Its modules are $K$-modules
with equivariant $\g$-action restricting on $\mathfrak t$ to
the differential. For an ordinary $K$-module $V$ form
$P(V)=U\otimes_R V$, where $U=U(\g)$ and $R=U(\mathfrak t)$.
Use left multiplication and the diagonal $K$-action, adjoint
on $U$. Its differential is
$[d,w]\otimes v+w\otimes dv=dw\otimes v$, giving a $G$-module.
This induction is finite and exact. Indeed $U$ is free as a right
$R$-module on the finite object $S(\mathfrak a)$. In the underlying
semisimple category $\Ver_p$, lift its graded pieces through the
PBW filtration and multiply on the right,
obtaining an isomorphism on the associated graded objects
\cite[Corollary~5.19]{VenkateshHC}.
Thus $\Hom_K(V,k)=\Hom_G(P(V),\one)$ is exact in $V$,
so $K$ is linearly reductive by rigidity.

By Nagata's theorem \cite[Lemma~8.19 and proof]{CEOFrob},
$K^\circ=D(\Lambda)=\operatorname{Spec}k[\Lambda]$ for a finitely
generated abelian group $\Lambda$ whose torsion is $p$-primary, and $K/K^\circ$ is
finite of order prime to $p$.

\proofstep{First use of the section.}
The obstruction to $\mathfrak a$ being a Lie ideal is the
$\mathfrak t$-component of its bracket. We will construct a map
that is the identity on $\mathfrak t$ and kills every bracket.
Consider $P(k)=U/J$ for the \emph{left} ideal $J=U\mathfrak t$.
Its augmentation splits over $G$. Lift the image of $1$ under a
section to $e:\one\to U$ of $K^\circ$-weight zero. A sufficiently
large PBW piece surjects onto $P(k)$, and taking weight zero is
exact even with $p$-torsion. Thus $e$ has augmentation one and
$de=ed$ for $d\in\mathfrak t$ by differentiating conjugation.
Let $I$ and $R_+$ be the augmentation ideals of $U$ and $R$.
Since the section is $\g$-linear, $Ie\subseteq J$. It follows
that right multiplication by $e$ gives a map
\[
 \g\longrightarrow J/IJ\simeq \one\otimes_U J\simeq
 R_+/R_+^2=\mathfrak t,\qquad
 x\longmapsto xe\bmod IJ .
\]
The first quotient takes coinvariants for left multiplication.
For the remaining identifications, right freeness gives
$J=U\otimes_R R_+$ by multiplication and $\mathfrak t$ is abelian.
The map kills brackets since $I^2e\subseteq IJ$. On $\mathfrak t$
it is the identity since $de-d=(e-1)d\in IJ$.
Every morphism from $\mathfrak a$ to a sum of units vanishes,
so the kernel is exactly $\mathfrak a$. This proves the ideal assertion.

\proofstep{Second use of the section.}
The ideal $\mathfrak a$ is $K$-stable, hence an adjoint
$G$-submodule. Semisimplicity splits the quotient in this module
category. Its only possible underlying complement is $\mathfrak t$,
since $\Hom(\mathfrak t,\mathfrak a)=0$. Now both summands are
ideals, so they commute and $U=U(\mathfrak a)\otimes R$.
In particular $P(k)$ restricts to the regular $U(\mathfrak a)$-module.
This module is projective because maps out of it are computed
by applying $\Hom_{\Ver_p}(\one,-)$ to the underlying objects.
Our section exhibits $\one$ as a summand. Tensoring a projective
with any finite module preserves projectivity by rigidity, so
every finite $\mathfrak a$-module is projective.

Finally $K^\circ$ acts trivially on $\mathfrak a$. Indeed the ordinary
automorphism group of $\mathfrak a$ is finite \'etale \cite[Lemma~6.3]{ACEOPSVer}.
An ordinary derivation $\delta$ defines the module
$x\cdot(y,c)=([x,y]+c\delta(x),0)$ on $\mathfrak a\oplus\one$.
Since $\Hom(\one,\mathfrak a)=0$, splitting over $\one$ forces
$\delta=0$, so this group of finite type has zero tangent space. The semidirect product now has the
given Harish--Chandra pair. Its exponential factor is connected
since the finite PBW coalgebra filtration makes the dual augmentation
ideal nilpotent.
\end{proof}

\subsection{The reduction and its converse}\label{cat:components}

Passing from the identity component to the whole group requires
some care. The component group may have representatives whose
products do not agree with our choices. The discrepancy supplies
the coherence maps in the action on the category of modules.
\begin{lemma}[Descent]\label{cat:descent}
Let $H\triangleleft G$ in $\D$ have finite constant quotient
$\Gamma$ with representatives in $G(k)$. If a constraint
$\eta_+$ on $G$ factors through $H$, then
$\mathcal A_\D(G,\eta_+)\simeq\mathcal A_\D(H,\eta_+)^\Gamma$.
\end{lemma}
\begin{proof}
Choose representatives $s_\gamma$ with $s_1=1$. Put
$\alpha_\gamma=\operatorname{Ad}(s_\gamma)|_H$ and
$c_{\gamma,\delta}=s_\gamma s_\delta s_{\gamma\delta}^{-1}$.
Conjugation by $\eta_+$ fixes the representatives by naturality
on $\mathcal O(G)\to\one$. For an $H$-representation $\rho$, the functor $T_\gamma$ sending $\rho$ to
$\rho\alpha_\gamma^{-1}$ preserves compatibility. The maps
$\rho(\alpha_{\gamma\delta}^{-1}(c_{\gamma,\delta}))$ identify
$T_\gamma T_\delta$ with $T_{\gamma\delta}$ by
$\alpha_\gamma\alpha_\delta=\operatorname{Ad}(c_{\gamma,\delta})\alpha_{\gamma\delta}$.
Coherence is the identity $c_{\gamma,\delta}c_{\gamma\delta,\nu}
=\alpha_\gamma(c_{\delta,\nu})c_{\gamma,\delta\nu}$ obtained by
multiplying three representatives.
An equivariant structure $u_\gamma:T_\gamma V\to V$ satisfies
$u_\gamma u_\delta=\rho(c_{\gamma,\delta})u_{\gamma\delta}$,
since $u_\gamma\rho(h)u_\gamma^{-1}=\rho(\alpha_\gamma(h))$.
Thus $hs_\gamma\mapsto\rho(h)u_\gamma$ on each translate gives
exactly a compatible $G$-action in $\D$, with no group section required.
\end{proof}

We now prove the categorical reduction independently of the
classification of simple linearly reductive Lie algebras in
Sections~\ref{cons:structure}--\ref{cons:completion}.
\begin{theorem}[Reduction]\label{cat:reduction}
The presentation in Theorem~\ref{cat:theorem}, including its
converse, holds if the product of the $\mathcal B_Q$ in
\eqref{cat:formula} is replaced by $\boxtimes_{j=1}^r\mathcal B(\mathfrak b_j)$ for
arbitrary nonabelian simple linearly reductive Lie algebras in
$\Ver_p$, allowing repetitions. At $2,3$ use the empty product.
\end{theorem}
\begin{proof}
For $p\ge5$ every such algebra lies in $\D$, has no unit summand
and has a unique anchor by \cite[Propositions~3.1, 3.14 and
Theorem~3.4]{ACEOPSVer}.

Let $\C$ be semisimple of moderate growth with a tensor generator.
Split exact sequences give
Frobenius exactness, so \cite[Theorem~7.13]{CEOFrob} supplies
$F:\C\to\Ver_p$. Its group $G$ has semisimple full representation
category by \eqref{cat:tannaka}. A generator $X$ embeds $G$ as a
closed subgroup of $\mathrm{GL}(F(X))$. Indeed commuting with
all morphisms between tensor words in $X,X^*$ imposes closed
equations and suffices by passage to sums and summands.
Thus $G$ has finite type.

For $p\ge5$ apply Lemma~\ref{cat:hcp}. Splitting the adjoint module of
$\mathfrak a$ gives simple ideals, since different summands commute.
Each is linearly reductive by inflation along the projection and nonabelian by
\cite[Lemma~3.3]{ACEOPSVer}. Thus $\mathfrak a=\bigoplus_j\mathfrak b_j$,
and $\exp(\mathfrak a)=\prod_j\exp(\mathfrak b_j)$ by tensoring
enveloping algebras. At $2,3$ the targets are respectively ordinary
and super vector spaces. At $3$ the supergroup is ordinary by
\cite[Proposition~7.2]{MasuokaSuper}, since every rational
supermodule is a sum of finite submodules, hence semisimple.
Thus $G=K$ at $2,3$ and the same ordinary structure theorem
applies, with trivial exponential factor.

In particular $G$ is even. The constraint restricted to $\pi(\D)$
lands in $H=G^\circ$ by connectedness. For $p\ge5$ its differential
on $D(\Lambda)$ is zero since $\Hom(\s,\one)=0$, and that on each
$\mathfrak b_j$ is its anchor by the canonical adjoint action.
Write $\eta_+$ for this restriction. The trivially constrained
$D(\Lambda)$ gives $\mathrm{Vec}_\Lambda$, since objects with
trivial canonical action are sums of units by \eqref{cat:tannaka}
for $\mathrm{Vec}\to\D$. Lemma~\ref{cat:product} therefore gives
the asserted product for $\mathcal A_\D(H,\eta_+)$.

The components have representatives in $K(k)$ by algebraic
closedness. Thus Lemma~\ref{cat:descent} gives the equivariantization
by $\Gamma=K/K^\circ$.

For odd $p$ the image $z$ of the parity involution under the
original constraint is central since $G$ is even. It grades
$\mathcal A_\D(G,\eta_+)$ by eigenvalues. The functor
$V\mapsto V_+\oplus(\eps\otimes V_-)$ lands in $\C$ because
compatibility requires $z$ to act by parity. Removing $\eps$
is inverse and the super symmetry gives the stated sign
after descent. At $2$ no change is needed.

Conversely the product is semisimple and has a generator $Y$
from the fusion factors and finitely many generating lines.
Equivariantization preserves semisimplicity by averaging.
Write $U$ for forgetting equivariance and $I$ for induction
by summing the translates. Then $I(Y)\oplus I(\one)$ generates.
Indeed $U(S)$ is a summand of $U(W)$ for a sum $W$ of words
in $I(Y)$ and its dual, since $Y$ splits off $UI(Y)$.
Averaging makes $S$ a summand of $IU(S)$ and
hence of $IU(W)\simeq W\otimes I(\one)$ by equivariance.
The faithful exact forgetful functor to $\D$ bounds lengths of
tensor powers by powers of the Frobenius--Perron dimension of
the image. Changing symmetry preserves these properties.
\end{proof}

\subsection{Detecting a missing factor}\label{cat:obstructions}
The reduction gives a test of completeness. It suffices to test
fusion categories, although the statement of
Theorem~\ref{cat:theorem} allows infinitely many simples.

\begin{proposition}\label{cat:detector}
Fix $p\ge5$ and any collection of nonabelian simple linearly
reductive Lie algebras. Finite products of their based categories suffice in
\eqref{cat:formula} for all symmetric fusion categories if and only if the
collection represents every such Lie algebra up to isomorphism.
\end{proposition}
\begin{proof}
One direction follows from Theorem~\ref{cat:reduction}, since
an isomorphism preserves the unique anchor. Conversely take any
such $\mathfrak b$ and present the fusion category
$\mathcal B(\mathfrak b)$ using this collection.
Forgetting equivariance and tensoring the underlying objects in
$\D$ gives a fiber functor to $\Ver_p$ after attaching $\eps$ to
degree one of the optional grading. By uniqueness
\cite[Theorem~7.13]{CEOFrob} it is isomorphic to the usual forgetful
functor, whose values lie in $\D$. Thus the grading is trivial and
the comparison takes place in $\D$.

The subcategory $\Rep_k(\Gamma)$ of equivariant sums of units
induces a map $\exp(\mathfrak b)\to\Gamma$ by reconstruction,
since the fiber functor on it is the ordinary forgetful functor
followed by inclusion in $\D$.
Connectedness makes it trivial, so all its representations become
sums of units and $\Gamma=1$. By Lemma~\ref{cat:product},
\[
   \exp(\mathfrak b)\simeq D(\Lambda)\times
                           \prod_j\exp(\mathfrak b_j).
\]
The classical subgroup on the left is trivial as a \emph{scheme},
so $\Lambda=0$, even for $p$-torsion. Taking Lie algebras leaves
exactly one factor by simplicity.
\end{proof}

The same test applies if the sign is taken first, as in
\cite[Conjecture~4.1]{CEO}. Compose forgetting equivariance with
the functor attaching $\eps$ in degree one. Its image is even
by uniqueness. Since every object before equivariantization is
a summand of a forgotten induced object, that grading too is trivial.

The order of the operations matters \cite[Remark~7.3]{ACEOPSVer}.
For odd $p$ a sign change takes $\Rep_k(\mathbb Z/2)$ to
$\mathrm{sVec}$. Changing the symmetry only before taking
equivariant objects would leave an ordinary $\Rep_k(\Gamma)$
inside. In $\mathrm{sVec}$ this forces $\Gamma=1$ since the only
nonunit simple has self-symmetry $-1$. Each based factor has no
nontrivial invertible object. Its underlying object would be
$\one$ in $\D$, with trivial action since $\Hom(\mathfrak b,\one)=0$.
Nor can $\Lambda$ have order two. Thus this order would miss
$\mathrm{sVec}$ unless an extra order-two grading factor were allowed.

\section{The common anchor}\label{cons:structure}\label{cons:preliminaries}

Theorem~\ref{cat:reduction} leaves us one task. Which simple
ideals can occur in $\mathfrak a$? We will often start with
a single constituent and form the subalgebra it generates.
For this strategy to work, the subalgebra must inherit
linear reductivity and contain the same copy of $L_3$.

Throughout Sections~\ref{cons:structure}--\ref{cons:existenceboundary}
we assume $p\ge5$ except where indicated. We use two indices.
The \emph{label} $i$ names the simple $L_i$. Its \emph{weight}
$n=i-1$ is the highest weight of the binary forms $V_n=S^n(k^2)$
representing it in the tilting model for $\SL_2$. We use $V_n$
also for its image in $\Ver_p$ when $0\le n\le p-2$.
For a Lie algebra $\g$ write
\[
 M_i=\Hom(L_i,\g),\qquad m_i=\dim_k M_i,\qquad
 \g=\bigoplus_{i=1}^{p-1}M_i\otimes L_i .
\]
Set $M_i=0$ outside this range. The odd line $\eps=L_{p-1}$
interchanges $L_i,L_{p-i}$. The fusion rule for $V_a\otimes V_b$
has outputs $V_c$ with multiplicity one, where $c$ runs by twos
from $|a-b|$ to $\min(a+b,2p-4-a-b)$ \cite[\S2.1]{EOV}.
Such a triple $(a,b,c)$ is \emph{admissible}. A projection to one
of these outputs will be called a channel of weight $c$.

\begin{lemma}\label{lem:operadic}
A linearly reductive operadic Lie algebra (skew bracket and Jacobi)
has PBW, meaning $S\g\simeq\gr U(\g)$, and splits into nonabelian
simple linearly reductive ideals.
\end{lemma}
\begin{proof}
Simple summands of the adjoint module are ideals and commute in
pairs. Their modules extend by zero. An abelian summand $I$ would
act on $\one\oplus I$ by the identity $I\otimes\one\to I$ and
zero on $I\otimes I$, a nonsplit extension. Thus the adjoint
representation is faithful, giving PBW by
\cite[Proposition~4.7 and Theorem~6.6]{EtingofPBW}.
\end{proof}

\begin{lemma}[{\cite[Theorem~8]{Zassenhaus}}]\label{lem:ordinary}
No nonzero ordinary finite-dimensional Lie algebra in positive
characteristic is linearly reductive.
\end{lemma}
\begin{proof}
For a basis $x_i$ choose monic additive polynomials $f_i$ killing
$\operatorname{ad}x_i$ by dependence of its iterated $p$-powers.
Then $z_i=f_i(x_i)$ are central in the enveloping algebra, which
is free over $k[z_1,\ldots,z_r]$ by PBW leading terms, using ordered
monomials with exponents below $\deg f_i$. Modulo
$(z_1^2,z_2,\ldots,z_r)$ the regular module is finite and $z_1$
acts nontrivially and nilpotently, contradicting semisimplicity.
\end{proof}

\begin{proposition}\label{prop:invariantless}
A linearly reductive $\g$ has no unit summand. Its enveloping
algebra is finite and all subalgebras are linearly reductive.
In particular no nonzero subalgebra is abelian.
\end{proposition}
\begin{proof}
For a subalgebra $\lh$ with object complement $T$, PBW gives
$U(\g)\simeq S(T)\otimes U(\lh)$ as right modules, initially in
$\operatorname{Ind}(\Ver_p)$, by lifting the graded pieces of
$S(T)$ and multiplying. Indeed the natural surjection
$S(\lh)\to\gr U(\lh)$ is injective because its composite with the
map to $S(\g)$ is split injective. When $S(T)$ is finite,
induction is exact and finite, so restriction preserves injectives.
The trivial $\lh$-module is thus injective and rigidity gives the
same for every module. First take $\lh=M_1\otimes\one$.
Here $S(T)$ is finite since $S^aL_i=0$ for $i>1$, $a>p-i$
\cite[Proposition~2.4]{EOV}. Hence $\lh=0$ by Lemma~\ref{lem:ordinary}.
Now the argument applies to every subalgebra, and
Lemma~\ref{lem:operadic} applies to each of them
\cite[Proposition~3.1 and Lemmas~3.2--3.3]{ACEOPSVer}.
\end{proof}

\begin{theorem}[{\cite[Theorems~3.4, 3.18 and Propositions~3.14, 3.17]{ACEOPSVer}}]
\label{thm:even}\label{thm:metric}
Every linearly reductive $\g$ lies in $\D$. If simple it has a
unique anchor, $m_3=1$ and nondegenerate Killing form
$B(x,y)=\tr(\operatorname{ad}x\,\operatorname{ad}y)$.
\end{theorem}

\begin{corollary}\label{cor:subalgebras}
Every nonzero subalgebra of such a simple $\g$ is simple, has the
same anchor and is nondegenerate for $B$. No two nonzero subobjects
commute.
\end{corollary}
\begin{proof}
Each simple ideal contributes an $L_3$, so there is only one.
The bracket fixes the scalar on the common anchor. The restriction
of $B$ is nonzero on that unique copy, hence nondegenerate by
simplicity. By Jacobi, centralizing a nonzero subobject entails
centralizing the algebra it generates, hence $\s$, which acts
nontrivially on every constituent.
\end{proof}

We will use two notions of dimension. The categorical dimension
$\dim X$ is the trace of the identity and lies in $k$.
The Frobenius--Perron dimension $\FPdim X$ in $\Ver_p$ is the
positive real dimension supplied by the fusion rules. In particular
a positive length does not by itself imply a nonzero trace.
\begin{proposition}\label{prop:trace}
For simple linearly reductive $\g$, $d=\dim\g=\sum i m_i\ne0$ in $k$.
\end{proposition}
\begin{proof}
In the semisimple module category evaluation and coevaluation pair
nontrivially on the unique unit of $\g^*\otimes\g$ by Schur's lemma.
\end{proof}

\proofstep{The models for comparison.}
We shall identify an unknown simple algebra by comparing it
with a principal image. The following result supplies the models
independently of Theorem~\ref{thm:globalclassification}. We use the notation
of Section~\ref{sec:factorlist} even for types omitted from the
table because of coincidences.
\begin{proposition}\label{cons:principalallmodules}
For a simple type $Q$ of Coxeter number $h_Q<p$,
$\mathcal B(\g_p(Q))\simeq\mathcal B_Q$.
The principal image is linearly reductive and simple if nonzero.
\end{proposition}
\begin{proof}
The based equivalence for the principal map $\s\to\g_p(Q)$ is \cite[Theorem~3.3.2(2) and Proposition~3.3.9]{CEN}
on the root lattice. The image is even and has no unit summand
by the folding formula below. Thus Lemma~\ref{cat:based} identifies
all modules with $\mathcal B_Q\boxtimes\Ver_p$, semisimple.
This recovers \cite[\S4]{EH}.

For each exponent $e$ of $Q$ the ordinary principal weight is $2e$.
In the Grothendieck ring, where $[X]$ denotes the class of $X$,
a label above $p$ cancels its reflection across $p$.
More precisely, principal restriction
\cite[\S4.2]{CEO}, \cite[\S4.3]{CEN} gives
\begin{equation}\label{cons:folding}
 [\g_p(Q)]=\sum_e c_p(2e+1),\qquad
 c_p(i)=
 \begin{cases}
  [L_i]&i<p,\\
  0&i=p,\\
  -[L_{2p-i}]&p<i<2p .
 \end{cases}
\end{equation}
Since $e\le h_Q-1$, every label lies between $3$ and $2p-3$,
so folding gives no unit. Also $m_3\le1$ since exponent $1$
occurs once. Each simple ideal contributes one anchor, proving
simplicity when the image is nonzero. Use $1,\ldots,r$ for $A_r$
and the odd numbers through $2r-1$
for $B_r,C_r$.
For $D_r$ append $r-1$ to those of $B_{r-1}$. For the others use
\[
\begin{array}{cl@{\qquad}cl}
 G_2&1,5&E_6&1,4,5,7,8,11\\
 F_4&1,5,7,11&E_7&1,5,7,9,11,13,17\\
 &&E_8&1,7,11,13,17,19,23,29 .
\end{array}
\]
\end{proof}

In comparing generated algebras it suffices to intertwine the
actions of the generators and match the generators themselves.
Indeed their iterated actions span the generated algebra by Jacobi,
which extends intertwining to every iterated bracket.

\section{Counting invariant polynomials}\label{cons:invariants}

The next two sections recover a symmetry of the bracket from the
underlying object. First we count invariant polynomials, without
choosing any generators of the Lie algebra. We will then show that
there are just enough polynomials of small degree to prescribe
their gradients on the anchor.

Let $\g$ be linearly reductive and list its labels
$i_1,\ldots,i_r$ with multiplicity. Put $d_j=(i_j+1)/2$ and
write $A=(S\g^*)^\g$ for the algebra of invariant polynomials,
the subobject of the symmetric algebra killed by $\g$.
Write $A_a$ for its part of polynomial degree $a$.
By an ordinary complete intersection we mean a polynomial algebra
over $k$ modulo a regular sequence.

\begin{theorem}\label{tech:thm:CI}
$A$ is an ordinary complete intersection with generator degrees
$d_j$ and relation degrees $p+1-d_j$. Thus
\[
 \operatorname{Hilb}_A(t)=\prod_j\frac{1-t^{p+1-d_j}}{1-t^{d_j}}.
\]
\end{theorem}

For $\g=\s=L_3$ at $p=5$ the theorem predicts one invariant
generator of degree $2$ and one relation of degree $4$. Thus
$A$ has basis $1,q$, where $q$ is the Killing quadratic and $q^2=0$.

The diagonal anchor acts canonically and kills $A$, so $A$ is
supported on the unit \cite[Proposition~2.10]{Newton}.
It is finite by self-duality and the symmetric power bound above.
The proof compares two computations of the cohomology of one
complex. Its filtration gives the generator degrees of $A$.
Forgetting the filtration gives the degrees of the relations.
We write $\Lambda$ for the exterior algebra and use
$H^\bullet_{\CE}$ for Chevalley--Eilenberg cohomology.
\begin{theorem}[Etingof--Hu {\cite[Theorem~1.1]{EH}}]\label{prop:fullCE}
Let $V$ be the graded vector space with one basis vector of
degree $i_j$ for each $j$. In $\D$ the cohomology
$H^\bullet_{\CE}(\g,\one)$ is $\Lambda(V)$. For a finite
$\g$-module $X$ in $\D$, let $X^\g$ be its largest subobject
killed by the action. Inclusion of this subobject induces
$H^\bullet_{\CE}(\g,X)\simeq\Lambda(V)\otimes X^\g$.
\end{theorem}

Temporarily double the polynomial grading, writing $A^{2a}=A_a$.
In the Weil algebra place two copies of $\g^*$ in degrees one
and two. Denote the corresponding universal $\g$-valued elements
by $\omega$ and $F$, respectively. The invariant complex and the
differential before taking invariants are
\[
 W=(S(\g^*[2])\otimes\Lambda(\g^*[1]))^\g,\qquad
 d\omega=F-\tfrac12[\omega,\omega],\qquad dF=-[\omega,F],
\]
where $d^2=0$ by Jacobi. Let $\mathcal F^a$ consist of terms with
at least $a$ factors $F$. The differential preserving their number
is the Chevalley--Eilenberg differential with coefficients
$S^a\g^*$. Here the alternating norm identifies the exterior algebra
on generators with alternating cochains even in degrees at least
$p$ \cite[Lemma~2.2]{EH}. Taking invariants is exact, so the first
page has terms $A^{2a}\otimes\Lambda(V)^b$ in total degree $2a+b$,
with the indicated product. Invariant polynomials in $F$ are closed
because $dF$ is the infinitesimal adjoint action.

Changing generators to $\omega,d\omega$ gives the Koszul differential.
For $L_i$ the sole positive homology is a unit in exterior degree
$i$ and symmetric degree $p-i$ \cite[Proposition~5.1]{EtingofPBW}.
Thus K\"unneth gives $H(W)=\Lambda(Z)$ with $|Z_j|=2p-i_j$.
Indeed the generators are odd, and before taking invariants the
homology is a sum of units with necessarily trivial action since
$\Hom(\g,\one)=0$. In particular $H^q(W)=0$ for $1\le q\le p+1$.

The vanishing range lets us lift one exterior generator at a time.
The point is to make its differential a pure polynomial, with
no remaining exterior variables.
\begin{lemma}\label{tech:lem:puretransgression}
There are $z_j\in W^{i_j}$ with $dz_j=f_j\in A^{i_j+1}$ whose
restrictions at $F=0$ freely generate $\Lambda(V)$ as an exterior
algebra.
\end{lemma}
\begin{proof}
Proceed through even $N=4,\ldots,p-1$. For indices with $i_j<N-1$
take $P=k[x_j]$, $|x_j|=i_j+1$. Inductively $x_j\mapsto f_j$
identifies $P$ with $A$ below degree $N$, initially since $A^2=0$.
Map the Koszul algebra $K=P\otimes\Lambda(u_j)$, $du_j=x_j$,
to $W$ by $u_j\mapsto z_j$. Filter by half the polynomial degree,
placing $u_j$ in filtration zero.

For $R=K,W$ put $\bar R=R/\mathcal F^{N/2}R$ with $\mathcal F$
this filtration. In each remaining column the first-page map
\[
 P^{2a}\otimes\Lambda(u_j)\longrightarrow A^{2a}\otimes\Lambda(V)
\]
is injective. Indeed the old classes freely generate an exterior
subalgebra, as changing generators by lower products is triangular.
The column differential on the source is zero. Thus every nonzero
leading term there maps to a nonzero cohomology class of its column
and in particular to a nonzero cochain. The map preserves least
filtration degree, so the inclusion $\bar K\subset\bar W$ is strict.
The cohomology sequence in each column now identifies the quotient
first page with the displayed cokernels. In total degrees up to $N$
the only classes left are the new generators $V^{N-1}$ in column
zero. Multiplying one by any positive-degree factor takes it past
$N$. Consequently there is no differential into or out of these
classes.

The cutoff $\mathcal F^{N/2}R$ has no term of degree $N-1$.
Its degree $N$ consists exactly of pure polynomials. Thus in
$0\to\mathcal F^{N/2}R\to R\to\bar R\to0$, acyclicity of $R$
in degrees $N-1,N$ identifies $H^{N-1}(\bar R)$ by $[z]\mapsto dz$
with the closed pure polynomials of degree $N$. In $K$ the cutoff
also has no term of degree $N+1$, as $|u_j|\ge3$. Hence
$H^N(\bar K)=0$. The
cohomology sequence of $\bar K\subset\bar W$ gives
\[
 0\longrightarrow P^N\longrightarrow A^N\longrightarrow V^{N-1}
 \longrightarrow0 .
\]
The last map takes $f=dz$ to the class of $z|_{F=0}$ modulo products.
Lift a basis to polynomials $f_j$ and choose $dz_j=f_j$.
Adjoining the new variables gives agreement through $N+1$ by evenness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tech:thm:CI}]
Let $P$ now contain a variable for every index. The map
$A\otimes\Lambda(u_j)\to W$, $du_j=f_j$, induces an isomorphism
on first pages and hence on cohomology, since the filtrations
are finite in each degree. The source is $A$ tensored over $P$
with the Koszul resolution of $k$. Consequently
\[
 \operatorname{Tor}^P_\bullet(A,k)\simeq\Lambda(Z)
\]
as algebras graded by internal degree minus homological degree,
with $u_j$ in bidegree $(i_j+1,1)$.

We still have to prove that the $f_j$ generate $A$. The augmentation
ideal of Tor and its square are bigraded. Choose bihomogeneous
lifts of a basis of their quotient. There are $r$ lifts, all of
odd homological degree, because their total degrees are odd and
the internal degrees are even. Their product is nonzero. In
$\Lambda(Z)$ its top coefficient is the determinant of their
linear parts. But the resolution stops in homological degree $r$,
so all $r$ degrees must be one. The lifts generate by nilpotence
of the augmentation ideal. Hence $\operatorname{Tor}_0^P(A,k)=k$,
which gives $P\twoheadrightarrow A$ by graded Nakayama.
For the kernel $I$, the space $I/P_+I=\operatorname{Tor}_1^P(A,k)$
therefore has internal degrees $2p-i_j+1$. These $r$ relations
form a system of parameters by finiteness of $A$, hence a regular
sequence in $P$. Halving degrees gives the stated presentation.
\end{proof}

\begin{corollary}\label{cons:lowdegreeinvariants}
There are no relations through degree $(p+1)/2$. Counting cyclotomic
factors in the integral Hilbert series gives, for every $s>1$,
\begin{equation}\label{tech:eq:cyclotomicbounds}
 \sum_{s\mid(i+1)/2}m_i\le\sum_{s\mid p+1-(i+1)/2}m_i .
\end{equation}
\end{corollary}

\section{Gradients and the canonical involution}
\label{tech:sec:kostantjets}\label{sec:canonical-involution}

Let $\g$ be simple linearly reductive. We want to test a bracket
on prescribed copies of its constituents. For each copy we will
construct an invariant whose gradient along the anchor takes
values in that copy. Put $D=(p-1)/2$, the largest possible
generator degree. Our polynomial formulas denote polarized
morphisms in degrees below $p$.

Put $q(a)=B(a,a)$ on $\s$. For $0\le b<D$ put $H_b=L_{2b+1}$
and let $K_b:S^b\s\to H_b$ multiply $b$ binary quadratics. Write
$K_b(a,x)$ for the pairing of $K_b(a)$ with $x\in H_b$ by a
nondegenerate invariant form, with $K_0(a,x)=x$.
For $u\le D$ the maps $q^{(u-g)/2}K_g$ exhibit the simple
quotients of $S^u\s$, one each for $0\le g\le u$, $g<D$,
$g\equiv u\bmod2$. Indeed $S^uV_2$ is tilting of highest weight
at most $p-1$, hence semisimple \cite[Lemma~1.1(a)]{DotyHenke}.
Its character gives these weights, plus the Steinberg summand at $u=D$.
The maps are nonzero by ordinary polynomial multiplication.
Below, $a^g$ in a binary form denotes $K_g(a)$.

The first derivative of an invariant vanishes along every
infinitesimal orbit. We need this equation in one argument at a
time. The next lemma says exactly which polynomial maps survive
the equation in a single argument. We call it the Ward equation.
\begin{lemma}[Ward quotient]\label{tech:lem:wardcokernel}
For $X=H_b$ with canonical action $\rho_X$ and $0\le t<D$,
taking negative powers as zero, we have the cokernel diagram
\[
 S^{t+1}\s\otimes X\xrightarrow{\delta} S^t\s\otimes X
    \xrightarrow{Q^b_t} S^{t-b}\s\longrightarrow0 .
\]
The maps send $a^{t+1}\otimes x$ to $a^t\otimes\rho_X(a)x$
and $a^t\otimes x$ to $a^{t-b}K_b(a,x)$ respectively, the latter
zero if $t<b$.
\end{lemma}
\begin{proof}
Test against $H_c$. By adjunction we seek maps
$F:S^t\s\to Z=X^*\otimes H_c$ satisfying $\rho_1(a)F(a)=0$,
where $\rho_1$ acts on $X^*$ by the dual action and trivially on
$H_c$. The underlying object, by fusion, is
$Z=\bigoplus_{g=l}^h H_g$, $l=|b-c|$, $h=\min(b+c,p-2-b-c)$.
In fact $Z$ is simple for the first action alone. In
\eqref{cat:tannaka} for $\mathrm{Id}_{\D}$ it corresponds to
$X^*\boxtimes H_c$, since $\pi(\D)=\exp(\s)$ and $\s$
generates $U(\s)$. This action changes $g$ by at most one.
A missing arrow between consecutive summands in either direction
would therefore give a proper stable initial or final segment.

The copies of $H_g$ in $S^t\s$ have $g$ of the same parity as
$t$. In $S^{t+1}\s$ the parity is reversed. Thus the map
$F(a)\mapsto\rho_1(a)F(a)$ has a path matrix on
$[l,\min(h,t+1)]$, alternating inputs and outputs.
On the input $q^{(t-g)/2}K_g$ each adjacent entry is a nonzero
scalar times $q(a)^{(t-g)/2}$ times the corresponding projection
of $a\otimes a^g$. Upward projection is multiplication.
In binary variables $x_i,y_i$ for the two factors, downward
projection is proportional to
$(\partial_{x_1}\partial_{y_2}-\partial_{y_1}\partial_{x_2})^2$
followed by identifying variables. At $a=xy$ it gives
$-2g^2a^{g-1}$ and $q(a)\ne0$. These entries survive since
$2(t+1)\le p-1$ and the target summands are nonnegligible.

Eliminate from an endpoint. An output there forces its neighboring
input to vanish and the equations propagate this zero along the
path. With two input endpoints, the first input determines the
others freely. Thus the kernel is one-dimensional exactly in
the latter case, and zero also for the empty path. Truncation
at $t+1$ ends at an output. When $h=p-2-b-c$ the endpoints $l,h$
have opposite parity. The only possibility is therefore
$b+c\le t$ with $t-b-c$ even, precisely the rule
for $H_c$ in $S^{t-b}\s$. Then the map induced by $Q_t^b$ is
nonzero since $K_b(a)\otimes K_c(a)$ multiplies to $K_{b+c}(a)$.
Finally $Q_t^b\delta=0$ since $a$ kills $a^b$.
\end{proof}

We now count the first nonzero terms transverse to the anchor.
Write $\g=\s\oplus\mathfrak m$ orthogonally for $B$ and filter
$A$ by the order of vanishing in $y$ of $f(a+y)$, for $a\in\s$,
$y\in\mathfrak m$. Write $\gr_N$ for the associated graded
algebra of this filtration. Define the gradient on $\g$ by
$B(\nabla f(x),v)=df_x(v)$ before restricting $x$ to the anchor.

\begin{theorem}\label{tech:thm:kostantjets}
Through total degree $D$, $\gr_N A$ is freely generated up to
truncation by $q$ and
$\zeta_\phi(a,y)=K_b(a,(\phi\otimes1)y_{2b+1})$,
where $1<b<D$, $\phi$ runs through a basis of $M_{2b+1}^*$ and
$y_i$ denotes the isotypic component. Thus each $v\in M_{2b+1}$,
$1\le b<D$, gives an invariant $f_v$ of degree $b+1$ with
$\nabla f_v(a)=vK_b(a)$, using $B$ before restriction.
\end{theorem}
\begin{proof}
Take the first nonzero normal term $F:S^{d-r}\s\otimes S^r\mathfrak m
\to\one$ of an invariant $f$ of degree $d\le D$. For $r>0$ the
term of order $r-1$ in $df_{a+y}([x,a+y])=0$, $x\in\mathfrak m$,
is $r F(a;[x,a],y,\ldots,y)=0$. Polarize to get the Ward equation
in every normal slot.

Fix copies $L_{2b_\nu+1}$ in those slots and remove them in order.
At slot $\nu$ the remaining anchor degree is
$t=d-r-\sum_{\mu<\nu} b_\mu$. By adjunction in the other slots
the current map factors as $G\circ(Q^{b_\nu}_t\otimes1)$ or is zero.
For a later slot $j$, write $W_j$ for precomposition by its Ward
operator at the relevant degree. Then
\[
 0=W_j\bigl(G\circ(Q^{b_\nu}_t\otimes1)\bigr)
   =W_j(G)\circ(Q^{b_\nu}_{t+1}\otimes1).
\]
Both sides extract $K_{b_\nu}(a,x_\nu)$ and act by $a$ in slot $j$.
A later slot implies $r\ge2$, so $t+1\le d-r+1\le D-1$.
Hence the last map is epic and $W_j(G)=0$. With a single slot
no higher quotient is needed.

The final map is $S^u\s\to\one$ for $u=d-\sum(b_\nu+1)$.
It vanishes unless $u$ is even and nonnegative, when it is a
multiple of $q^{u/2}$. This also covers the case $r=0$ of no
normal slots.
Restoring and symmetrizing the slots embeds the associated graded
in the span of the indicated monomials. In each degree $d\le D$
their formal number equals $\dim_k A_d$ by
Theorem~\ref{tech:thm:CI} and $m_3=1$. Hence there is equality,
the monomials are independent, and every one occurs.
Lift $\zeta_\phi$ with zero constant normal term and use metric
duality on $M_{2b+1}$ to prescribe $v$. For $b=1$ and $v$ equal
to $c$ times the anchor, take $f_v(x)=cB(x,x)/2$.
\end{proof}

\begin{lemma}\label{tech:lem:commutingexactgradients}
These gradients commute at a common argument.
\end{lemma}
\begin{proof}
Before restriction to the anchor, invariance gives
$[a,\nabla f(a)]=0$ for $a$ in $\g$. Substitute $x=\nabla f(a)$
in the equivariance identity $[x,\nabla g(a)]=d(\nabla g)_a([x,a])$.
The combined degree is at most $2(D-1)=p-3$, so polarization
is valid.
\end{proof}

To turn commutation into a sign rule we must know when a
trilinear form can vanish on three such gradients. The binary
form calculation below rules this out for even total half-weight.
\begin{lemma}\label{tech:lem:zeroweighttrivalent}
If $T:L_{2a+1}\otimes L_{2b+1}\otimes L_{2c+1}\to\one$ is nonzero
and $a+b+c=2s$, then $T(K_a(x),K_b(x),K_c(x))\ne0$.
\end{lemma}
\begin{proof}
Pair this composite with $s$ symmetrized copies of the inverse
metric on $\s$. This averages over perfect matchings of three
blocks of sizes $a,b,c$. Write $[ij]=x_i y_j-y_i x_j$.
A pair within a block dies since the inverse metric is
proportional to $[12]^2$. Every remaining matching gives the same
nonzero multiple of
$[12]^{a+b-c}[23]^{b+c-a}[31]^{c+a-b}$.
This spans the ordinary invariant line since ratios of invariants
are constant on the dense orbit of distinct triples in
$(\mathbb P^1)^3$. It survives by fullness and fusion and pairs
nontrivially with $T$ by multiplicity one. The number of such
matchings is $a!b!c!/((s-a)!(s-b)!(s-c)!)$ by assigning partners
between blocks. This and the total $(2s)!/(2^s s!)$ are units
since fusion gives $2s\le p-3$.
\end{proof}

\begin{theorem}\label{tech:thm:canonicalinvolution}
The sign $(-1)^{(i+1)/2}$ on each $M_i\otimes L_i$ defines a
Lie involution $\theta$, possibly trivial, central in the ordinary
automorphism group. For any Lie involution
the fixed algebra $\lh$ is simple and the negative eigenspace $M$,
if nonzero, is a simple orthogonal $\lh$-module.
\end{theorem}
\begin{proof}
Restrict $B([x,y],z)$ to arbitrary copies of the three constituents
in the preceding lemma. It vanishes on the three covariants by
commutation of gradients, so a nonzero channel requires $a+b+c$
odd. The three signs then multiply to $(-1)^{a+b+c+3}=1$,
so the output sign is the product of the input signs.
Centrality follows from preservation of isotypic components.

Every involution fixes the unique anchor. Apply
Corollary~\ref{cor:subalgebras}. The eigenspaces are orthogonal
and nondegenerate. For $0\ne U\subseteq M$ an $\lh$-submodule,
$[U,U]$ is a nonzero ideal of $\lh$. Thus by Jacobi
$M=[\s,M]=[[U,U],M]\subseteq[U,\lh]\subseteq U$.
\end{proof}

\begin{corollary}\label{tech:cor:symmetricextensionuniqueness}
Given $\lh$ and this module the extension is unique up to
isomorphism fixing $\lh$.
\end{corollary}
\begin{proof}
By Schur's lemma each restricted form is unique up to scalar.
Invariance gives $B([u,v],x)=B(x\cdot u,v)$ for $u,v\in M$,
$x\in\lh$. Rescaling $M$ absorbs the ratio of the two scalars.
\end{proof}

\section{The classical sector}\label{cons:classical}
The presence of $L_5$ or $L_7$ lets us recognize a matrix algebra.
We move down from the greatest weight. A step up followed by a
step down is an endomorphism of one multiplicity space. Jacobi
determines these endomorphisms successively once we know the top
one or two weights. The matrix examples will realize all possible
initial values.

\subsection{How we compute a bracket}\label{tech:sec:recoupling}
The subscript in $[U,U]_i$ is the \emph{label} of the output $L_i$.
The subscripts on arrows between multiplicity spaces are
\emph{weights}. For example, we compute the action of $L_7$
with a binary form of degree six.

Fix a basis $x,y$ of $k^2$, and write $[ij]=x_i y_j-y_i x_j$ for
the determinant on two sets of variables. For an admissible triangle
$(a,b,c)$ let $h=(a+b-c)/2$. We use Newton's maps to include
$V_c$ in $V_a\otimes V_b$ and project back
\cite[Sections~1.1--1.3]{Newton}.
\[
 I_c^{ab}(x^c)=[12]^h x_1^{a-h}x_2^{b-h},\qquad
 P_c^{ab}=\frac{(c+1)!}{h!(c+h+1)!}
 (\partial_{x_1}\partial_{y_2}-\partial_{y_1}\partial_{x_2})^h
 \big|_{1=2}.
\]
The inclusion is specified on a highest vector. In the projection
we first differentiate and then identify the two pairs of variables.
Each application of the differential operator to the highest
vector reduces the current determinant exponent $i$ by one with
factor $i(c+i+1)$, starting with $i=h$.
Thus $PI=1$. With $x^2,xy,y^2$ representing $e/2,-h_0/4,-f/2$
in the standard triple, the canonical action is $\kappa_a P_a^{2a}$
with $\kappa_a=(a+2)/4$. For even weights, forms $P_0^{aa}$ make
the trivalent pairings cyclic. Indeed on powers of linear forms the
pairing is the product of the three cyclic determinants raised to
$h,j,l$ (cyclically defined), times
$(-1)^l a!b!c!/(h!j!l!(h+j+l+1)!)$, with all three exponents of
like parity. Thus rotating a trivalent pairing takes the ordinary
adjoint on multiplicity spaces. Rescale the invariant form so its
restriction to the anchor is $P_0^{22}$. On each multiplicity
space let $(-,-)$ denote the remaining factor of the form after
factoring out $P_0^{aa}$. A unit vector satisfies $(u,u)=1$, and the
coefficient of the bracket into the anchor is $\kappa_a(-,-)$.

The Jacobi identity compares two orders of coupling three inputs.
The number $\alpha(a,b,r;c,d;s)$ below is the scalar obtained
by first coupling weights $a,b$ through $r$ and then projecting
in the order that couples $b,c$ through $s$, with final weight $d$.

Put $H$ equal to the list of half-sums of
$(a,b,r),(c,d,r),(a,d,s),(b,c,s)$,
$K=(a+b+c+d,a+c+r+s,b+d+r+s)/2$ and
$\Delta(a,b,r)=\prod_{i=a,b,r}(t-i)!$ with $t=(a+b+r)/2$,
counting repetitions. Then \cite[equations~(1.2)--(1.3)]{Newton}
\begin{equation}\label{tech:eq:recoupling}
\begin{aligned}
 \alpha(a,b,r;c,d;s)\,\mathrm{id}_{V_d}
 &=P_d^{as}(1\otimes P_s^{bc})(I_r^{ab}\otimes1)I_d^{rc},\\
 \alpha&=\frac{(-1)^{s+(a-b-c+d)/2}(s+1)!\Delta(a,b,r)\Delta(c,d,r)}
 {r!\,(H_3+1)!(H_4+1)!}
 \sum_z
 \frac{(-1)^z(z+1)!}{\prod_{i\in H}(z-i)!\prod_{i\in K}(i-z)!}.
\end{aligned}
\end{equation}
Here $\max H\le z\le\min K$. For four inputs of weights $a,b,c,d$ write $[ij|kl]_s$ for the
pairing of multiplicity coefficients of brackets $ij,kl$ into
weight $s$.
By the involution every bracket has odd $h$, so its multiplicity
coefficient is symmetric on interchange. Projecting the first
three inputs of the paired Jacobi identity along
$(I_r^{ab}\otimes1)I_d^{rc}$ gives
\[
 [12|34]_r+\sum_s\bigl((-1)^{(a+b-r)/2}\alpha(b,a,r;c,d;s)[13|24]_s
 -\alpha(a,b,r;c,d;s)[23|14]_s\bigr)=0 .
\]
Drop inadmissible paths before reducing fractions. A test $r$ need
not occur in $\g$. For repeated generator inputs the commutator
in any channel $r\equiv2\bmod4$ has coefficients $2\alpha$,
since interchanging the first two factors negates the inclusion.

\subsection{Descent and comparison with matrix algebras}
We use type symbols for the principal images $\g_p(Q)$ from
now on. For an object $X$, $\slie(X)$ is the kernel of trace on
$X\otimes X^*$, and $\so(X)$ denotes the endomorphisms skew with
respect to a specified nondegenerate symmetric form.
\begin{theorem}\label{thm:classicalsector}
If a simple linearly reductive $\g$ contains $L_5$ or $L_7$, it is
one of
\[
 A_r\ (2\le r\le (p-3)/2),\qquad
 B_r,C_r\ (2\le r\le\lfloor(p-1)/4\rfloor),\qquad
 D_l\ (4\le l\le(p-3)/2).
\]
The repetitions are $B_2=C_2$ and $B_r=C_r$ at $p=4r+1$.
Here $m_5\le1$, $m_7\le2$, with $m_7=2$ only for $D_4$.
\end{theorem}

\begin{proof}
The idea is to match the last two weights to an actual matrix
algebra and then descend. By Jacobi a subobject stable under a
generator is stable under all its Lie words, and matching the
generator and its action identifies the generated algebra.

\emph{Matrix strings.}
For $3\le N\le(p-1)/2$, $\slie(L_N)$ has weights
$2,4,\ldots,2N-2$, each once. In $\End(V_{N-1})$ the ordinary
raising operator $e$ gives highest vectors $e^\ell$ of weight
$2\ell$, skew for the invariant form exactly when $\ell$ is odd.
Thus the skew subalgebra is $\so(L_i)$ for the odd $i$ among
$N,p-N$, using the odd line when the form is alternating.
Bracketing with $V_{2d}$ for $d=2,3$ connects adjacent weights
at distance $2d-2$ whenever both occur. Indeed
\[
 [e^d,[f,e^\ell]]=2d\ell\, e^{\ell+d-1}.
\]
Here $2\ell+2d\le2N\le p-1$, so the input splits by
Clebsch--Gordan. Only the Steinberg summand $V_{p-1}$ could
be discarded, and the displayed target has weight at most $p-3$.
The trace form pairs each weight perfectly and gives the reverse
arrows. The bracket of the generator with itself contains the
anchor by invariance. Thus $V_4$ generates the whole algebra,
and $V_6$, when present, generates its skew part.

A chosen generator copy $U$ acts between multiplicity spaces.
At weight $n$ write $E_n$ for the downward map, $R_n$ for the
map back to the same weight and $D_n$ for the upward map.
For a step of size $s$ the lower and upper \emph{returns} are
$D_{n-s}E_n$ and $E_{n+s}D_n$. An absent path contributes zero.
The algebra $H$ generated by $U$ is
simple, nondegenerate and contains the anchor by
Corollary~\ref{cor:subalgebras}. We apply descent to the adjoint
$H$ and to each simple $H$-summand of $H^\perp$, which splits by
linear reductivity. All are based.

\emph{The $L_5$ string.}
If $M_5\ne0$ take a unit vector $U\in M_5$. The only steps are
$\pm2$ by fusion and the involution. Channel $2$ gives
\[
 2\alpha_-D_{n-2}E_n+2\alpha_+E_{n+2}D_n=\kappa_4\kappa_n I,
 \qquad \alpha_\pm=\alpha(4,4,2;n,n;n\pm2).
\]
Here $\alpha_-=(n-2)(n-1)(n+6)/(n(n+1)(n+2))$ is a unit for
$4\le n\le p-3$. Apply the row at weight $4$ on the whole
of $\g$. There $\alpha_-=1/2$ and $\alpha_+$ is zero if present.
Thus $D_2E_4=\kappa_4^2 I$ factors through the unique anchor,
so $m_5=1$.

Start with a line at the top weight $2r$ of any of the indicated
modules. Descend by $E$. At every step the row determines the
lower return from the upper, initially zero, so $D$ takes each
new line back into the preceding one. The lines therefore span
by simplicity. These returns agree with those of $\slie(L_{r+1})$
by descent from the same top. Each nonzero model return forces
the next descending step to exist, all the way to the anchor.
This excludes a complement since $m_3=1$. In bases obtained
by descent, scaled to match $U$ at weight $4$, the actions agree,
proving the $A$ case.

\emph{Descent for $L_7$.}
Assume $m_5=0$ and $M_7\ne0$, hence $p\ge11$. The new difficulty
is that the generator can act within one weight. We first choose
a line whose bracket back to $L_7$ stays on that line.
For the quadratic map $\mu(U)=[U,U]_7$ on $M_7$ we need a
nonzero $U$ with $\mu(U)=aU$. In $\mathbf P(M_7\oplus k)$ the
equations $\mu(U)=tU$ cannot have only the solution $[0:1]$.
That point is simple, whereas a zero-dimensional intersection
has degree $2^{\dim M_7}$ by B\'ezout. Put $q=(U,U)$, which
at this stage may be zero.

Now $H$ lies in the positive part. Take simple summands of
$H^\perp$ in each sign separately, so the only steps are $0,\pm4$.
Put $T=(D_{n-4}E_n,R_n^2,E_{n+4}D_n)$ and $j=(n+2)/4$.
Since $[U,U]_3=2q$ and $[U,U]_7=aU$, channels $2,6$ on
returns and $6$ on descent give
\[
 A T^t=jqI,\qquad C T^t=aR_n/2,\qquad
 B_0R_nE_{n+4}+B_4 E_{n+4}R_{n+4}=a E_{n+4}/2 .
\]
Here $A,C$ have entries $\alpha(6,6,r;n,n;n+\delta)$
for $r=2,6$ and $\delta=-4,0,4$ in order, and
$B_\delta=\alpha(6,6,6;n+4,n;n+\delta)$.
In \eqref{tech:eq:recoupling}, $z-n$ starts at $1,3,5$ for $A$,
$3,3,5$ for $C$ and $5,7$ for $B$.
Before reduction modulo $p$, for $n\ge6$ each admissible sum
has two terms except $C_0$ with four. Thus
\[
 A_-=\frac{2(n-4)(n-3)(n+5)}{n(n+1)(n+2)},\qquad
 B_0=\frac{(n-2)(n-1)(n+12)}{(n+2)(n+3)(n+4)},
\]
\[
 C_-=-\frac{3(n-10)(n-4)(n-3)(n+3)(n+4)}
 {10n(n-2)(n-1)(n+1)(n+2)}.
\]
For $n\ge6$, $A_-$ is a unit except at $p-5$, where
$C_-=-9/35$. At $p-3$ only the first row through $n-4$
survives. The coefficient $B_0$ is a unit whenever
$6\le n\le p-7$.

Start with an eigenline of the top self-action and descend.
Once the upper return and $R_n$ preserve a line, one return
row forces its lower return to preserve it. The descent row makes
the new line stable under its self-action, which at weight $2$
is zero by fusion. Thus the lines span by simplicity.
In particular $H$ has just one $L_7$, so $q\ne0$ by nondegeneracy.
Normalize $q=1$. If $H$ ends at $6$, the first row there gives
$a^2=27/70$, using $D_2E_6=4$ on $U$. This fixes the only
remaining bracket coefficient up to reversing $U$. The skew
model in $\slie(L_4)$ has the same two weights and gives $B_2=C_2$.

\emph{The last edge.}
Consider any such string with top weights $n,n+4$, $n\ge6$.
Write $y,z$ for their self-actions, $v,w$ for their lower returns.
The upper return at $n$ is also $w$. Since the descent is nonzero,
$a/2=B_0 y+B_4z$. Keep $q$ in the equations to record scale.
With primes denoting evaluation at $n+4$, the return rows become
\[
\begin{aligned}
 A_-v+A_+w-jq+A_0y^2&=0,&
 A_-'w-(j+1)q+A_0'z^2&=0,\\
 C_-v+C_+w+(C_0-B_0)y^2-B_4 yz&=0,&
 C_-'w+(C_0'-B_4)z^2-B_0 yz&=0 .
\end{aligned}
\]
At $n=p-7$ omit the last equation and the missing self-action
at $n+4$, so $z=0$ and the terms $B_4z,A_0'z^2$ drop out.

Below this endpoint $v,w,q$ are uniquely determined and one
nonzero homogeneous quadratic constrains $[y:z]$.
Indeed for $n>6$ the right equations solve for $w,q$ since
$C_-'\ne0$, and the left ones eliminate $v$ with nonzero
coefficient on $y^2$, since
\[
 A_-(C_0-B_0)-A_0 C_-=
 -\frac{2(n-4)(n-3)(n-1)(n+8)(n+10)}
 {n(n+1)(n+2)^2(n+4)}\ne0 .
\]
For $n=6<p-7$ one has $C_-'=0$, $B_0=1/2$, so the last equation
is the required quadratic. On $v,w,q$ the two left equations
followed by the upper right have determinant $-189/220$ there.
At $n=p-7$ these three rows have determinant $88/7$, including
at $p=13$.
Thus there are at most two projective choices, only one when
$z=0$ is required. The zero pair is impossible since $q=1$,
which fixes scale up to a sign.

\emph{Comparison.}
Put $N=(n+6)/2$. In $\slie(L_N)$ take the weights congruent
to $n+4$ modulo four, with the skew algebra acting by brackets.
They end at exactly $n+4$. Below the endpoint $\slie(L_{N+1})$
gives a second such string. In each model normalize the trace form
on the anchor and take a unit $U$ at weight six. The trace form
is nondegenerate there by multiplicity one. The return equations
apply to either string, including the one outside the skew part.
These strings realize all choices.
To see distinctness take the defining module $L_i$ of each skew
algebra, with $i$ the corresponding odd label. Its only arrow is
a self-action $\eta$ at $n_0=i-1$ with $6\le n_0\le p-7$. The return
equations at $n_0$ give $A_0\eta^2=(n_0+2)/4$ and then
$2C_0\eta=a$ since $\eta\ne0$. Substitution yields
\begin{equation}\label{tech:eq:l7chainparameter}
 a^2=\Psi(i^2),\qquad \Psi(X)=\frac{18(X-19)^2}{5(X-4)(X-9)}.
\end{equation}
Clearing the monic denominators in
$\Psi((N+1)^2)-\Psi(N^2)$ gives
$90(2N+1)(N-2)(N+3)(N-4)(N+5)$, a unit for
$6\le N\le(p-3)/2$. Thus the projective choices differ since
$[y:z]$ determines $a^2$ at $q=1$.

At $p=17$ and $n=6$, for example, the last equation is
$yz=0$ up to a unit. The choices $[0:1]$ and $[1:0]$ give
$C_3$ and $B_3$ respectively. Dividing by either diagonal
would have lost a model.

Match the top edge, reversing $U$ if necessary.
The descent row with $B_0\ne0$ determines each preceding
diagonal from the next, down to weight $6$ or $8$.
The first return row determines each preceding lower return,
as below the top $n\le p-7$. Each model return is nonzero,
forcing descent to weight $2$ or $4$ according to the sign.
Neither occurs in $H^\perp$. In $H$ scale the descending basis
to match $U$ at weight $6$. Since $E_6(U)$ is twice the anchor,
this also matches the anchors. All forward arrows agree by
the equal returns, giving the skew model $B_r$ or $C_r$ with
$r$ its number of weights. At $p=4r+1$ both give the same
defining odd label.

\emph{Singletons.}
A simple summand in $H^\perp$ thus has one weight and is $L_i$
by taking an eigenline. The action embeds $H$ in $\so(L_i)$
since on weight $4j-2$ in $L_i^{\otimes2}$ transposition acts by
$(-1)^{i-2j}=-1$. The image contains $L_7$, hence the whole
skew algebra by the matrix calculation. Thus
$\lfloor\min(i,p-i)/2\rfloor=r$, so $i=2r+1$ or $p-2r$,
distinguished by \eqref{tech:eq:l7chainparameter} for $r\ge3$
and by excluding $5$ at rank two.
An automorphism of $H$ scales $U$. One of the last two
diagonals is nonzero, or $a\ne0$ at rank two. Since its weight
occurs once this forces scale one. Thus all identifications
$H\simeq\so(L_i)$ agree. Under this identification
$\Lambda^2L_i\simeq H$ as $H$-modules. An $H$-map from this
object into $\g$ is scalar on the given copy of $H$ and has
zero projection to $H^\perp$, since the complement has no anchor.
The bracket on each multiplicity line is therefore determined by
a scalar quadratic in the multiplicity vector.
An isotropic line would be abelian, so at most one copy occurs.
After rescaling it gives $\so(\one\oplus L_i)=D_{(i+1)/2}$.
The odd labels $7$ through $p-4$ give the stated range,
and the extra label is recoverable since $i=4r+3$ would force
$p=6r+3$. Only $i=7$ repeats $L_7$.
\end{proof}

\section{Recognizing exceptional algebras by their first brackets}
\label{cons:exceptional}

Let $\g$ be simple linearly reductive with $m_7=0$. Use
$W_i=M_{i+1}=\Hom(V_i,\g)$, indexed by highest weight.
The fixed algebra $\g^\theta$ has weights congruent to $2$ modulo
four. Since weight six is missing, we look first at $V_{10}=L_{11}$
and then at $V_{14}=L_{15}$. Either weight can occur with much
larger ones. We proceed in three steps.

First, a four-input Jacobi identity bounds the multiplicities at
the small weights. This makes it possible to specify one generator
and compute its first brackets. Next, we compare that generator
with the corresponding one in a model by putting the pair in a
direct sum. Finally, a lowest-weight argument tests for an
orthogonal complement. We apply this last test in the model as
well as in $\g$, since the comparison alone identifies only the
generated subalgebras. The weight-fourteen case will be completed
in Section~\ref{cons:residual}.

\begin{proposition}\label{tech:prop:firstpositivelabels}\label{tech:prop:l9multiplicity}
One has $m_9,m_{11}\le1$ for $p\ge17$ and $m_{15}\le1$
for $p\ge23$ if $m_{11}=0$. For $p\ge23$, $m_{11}=1$, let
$R$ be the diagonal action of a unit $U\in W_{10}$ on $W_{14}$.
An isotropic eigenvector of $R$ has eigenvalue $\lambda$ with
$\lambda^2=-648/385$.
\end{proposition}
\begin{proof}
We want a linear combination of Jacobi equations that sees only
the first few channels. Take four copies of $V_n$, with $n=8,10,14$.
Write $Q_{s,0},Q_{s,1},Q_{s,2}$ for the pairings of the two
multiplicity maps to $W_s$ corresponding to the three partitions
$12|34$, $13|42$, $14|23$, respectively. Put $u=[12][34]$,
$v=[13][42]$, $w=[14][23]$, so $u+v+w=0$. Write $n-1=3j+r$,
$0\le r<3$. The following invariant has the required cyclic symmetry
and a high order of vanishing at $u=0$.
\[
 F=\int_w^{-v}\!\bigl(x(x-w)(x+v)\bigr)^j
             \bigl(x+(v-w)/3\bigr)^r\,dx .
\]
This is polynomial integration in degree $n-1<p-1$.
The linear factor measures displacement from the centroid of the
three roots. Thus cycling $u,v,w$ translates the roots and
integrates over the next side of the triangle. The cyclic sum
is zero. Interchanging the first slots changes sign since $n$ is even.
Rescaling the interval shows that $u^{2j+1}$ divides $F$.

Write $t=(v-w)/u$. Up to scale $F=u^n H(t)$, where
\[
 H(t)=\int_{-1}^1(1-y^2)^j(y-t)^j(y-t/3)^r\,dy .
\]
For odd $l\le j+r$, the invariant
$(I_{2l}^{nn}\otimes I_{2l}^{nn})I_0^{2l,2l}$ equals
$-u^n P_l(t)/\binom{2l}l$ with $P_l$ the Legendre polynomial.
Indeed polarization gives
$u^{n-l}\sum_a\binom la^2(-v)^a w^{l-a}/\binom{2l}l$.
Expanding $H$ gives, for $n=8,10,14$ respectively, the coefficients
of $F$ on these channels up to scale
\[
 (h_2,h_6,h_{10})=(2/5,1,0),\quad(7/30,1,0),\quad
 (81/770,68/99,1).
\]
Inadmissible channels disappear under semisimplification.
Contract the paired Jacobi identity with $F$. The direct coefficient
in channel $s$ is $h_s$, since projection after inclusion is the
identity. The two crossed coefficients agree by alternation.
The cyclic identity makes their sum $-h_s$.
Hence the three forms $T_i=\sum_s h_s Q_{s,i}$ satisfy
$2T_0=T_1+T_2$ and its permutations, so they are equal.
For the multiplicity bounds the weight-six term is absent and the
weight-ten term either has zero coefficient or is absent by
hypothesis. Only the anchor contributes, with nonzero coefficient
$h_2\kappa_n^2$. Equality of the three pairings says that all
two-by-two minors of a nondegenerate form on $W_n$ vanish.
It follows that $\dim_k W_n\le1$.
In the last assertion there is one extra form $(Rx,y)$ by adjunction.
For $Rf=\lambda f$, $f\ne0$, $(f,f)=0$, choose $(f,x)=1$.
On $(f,f,x,x)$ both direct terms vanish and a crossed pairing
gives $0=h_2\kappa_{14}^2+\lambda^2=648/385+\lambda^2$.
\end{proof}

\proofstep{Reading the Jacobi equations.}
Suppose the first nonzero fixed space after the anchor is $W_m$
for $m=10$ or $14$ in the range of the proposition. It is a line.
Choose $U$ of norm one there. For a vector $x$ write $x^*=(x,-)$,
and for a linear map let the star denote the metric adjoint.
Denote the weight-$r$ coefficient of the bracket of $U$ with
itself by $B_r=[U,U]_{r+1}$. Thus $B_2=\kappa_m$ in the anchor
line and $B_m=aU$ for a scalar $a$.
On a based module in $\D$ supported in one residue class modulo
four let $U_{ij}$ be the ordinary linear map on multiplicity spaces
left after factoring the projection $V_m\otimes V_i\to V_j$ out
of the action of $U$. Steps are multiples of four of absolute
value $<m$. In the fixed algebra $U_{ji}=U_{ij}^*$.
The commutator with two copies of $U$ gives
\begin{equation}\label{eq:excquad}
 (B_r)_{ij}=\sum_s J_{ij}(r,s)U_{sj}U_{is},\qquad
 J_{ij}(r,s)=2\alpha(m,m,r;i,j;s),\quad r\equiv2\bmod4 .
\end{equation}
The coefficients are symmetric in $i,j$ by \eqref{tech:eq:recoupling}.
The left side is $\delta_{ij}\kappa_m\kappa_i I$ for $r=2$, and
$aU_{ij}$ for $r=m$. For three $U$ inputs the direct product
is the one through $s=r$, so use $J_{mj}(r,s)-\delta_{rs}$ with
zero right side. A row requires $(r,i,j)$. A path requires
$(m,i,s),(m,s,j)$. Always discard inadmissible entries before
reduction, retaining a test row even when $W_r=0$.

\subsection{The first brackets at weight ten}\label{tech:sec:l11generatedcore}

Take $m=10$ and $p\ge29$. Apart from the anchor and $U$ itself,
the only possible outputs of $[U,U]$ are $f=B_{14}$ and $b=B_{18}$.
We distinguish the cases in which neither, only $f$, or both
occur, and exclude the case of $b$ alone. Write $u=(f,f)$ and
$v=(b,b)$. These are squared norms, so a vanishing scalar does
not yet imply a vanishing vector.

We shall need the diagonal maps $R=U_{14,14}$, $T=U_{18,18}$,
$V=U_{22,22}$ and the raising maps $S=U_{14,18}$, $D=U_{14,22}$,
$E=U_{18,22}$. Row $2$ on three $U$ inputs to $10$ gives
$1-693a^2/338-220u/663+55v/78=0$.
For an example of a return to one weight, take rows $2,6,10$
at $(14,14)$. In increasing order of intermediate weight,
\[
 J_{14,14}\big|_{\{2,6,10\}\times\{10,14,18,22\}}
 (ff^*,R^2,S^*S,D^*D)^{\mathsf T}=(12I,0,aR)^{\mathsf T}.
\]
Deleting the $R^2$ column gives determinant $184/77$.
Thus the other three operators are polynomial in $R$.
In particular combining these rows with $7254,108080/3,29148$
gives
\[
 33120ff^*+1183R^2=87048I+29148aR .
\]
Hence $Rf=\lambda f$ if $f\ne0$, since $R$ preserves
$\im(ff^*)=kf$ even for isotropic $f$. Substituting $\lambda$
for $R$ in the system gives $u$ and $c_2$ with $S^*Sf=c_2 f$,
\[
 u=\frac{87048-1183\lambda^2+29148a\lambda}{33120},\qquad
 c_2=-\frac{33}{92}+\frac{298991}{112608}\lambda^2
                         -\frac{9317}{7176}a\lambda .
\]
Rows $6,10$ on three $U$'s to $14,18$ respectively, then
rows $6,10$ at $(14,18)$ eliminating $E^*D$, give
\[
\begin{aligned}
 S^*b&=(21a/13+49\lambda/34)f=c_1f,&
 Tb&=-11ab/26+40Sf/17,\\
 TS&=S(4477R/1020-44a/5)+121bf^*/26 .
\end{aligned}
\]
If $f=0$ read $\lambda f=0$.

\proofstep{The two short cases.}
If $b=f=0$ this closes on $L_3\oplus L_{11}$ with $a^2=338/693$.
For $b=0$, $f\ne0$ one obtains $Sf=0$, $\lambda=-102a/91$,
$a^2=14/187$, $u=1824/715$ and $D^*Df=6624f/1615$.
For $c=Df$, apply rows $6,10,18,18$ from $14$ to $18,22,26,30$
respectively to $f$. They give $E^*c=0$, $Vc=-195ac/133$ and
zero further rises from $c$ whenever admissible. The coefficients
on the path through $22$ are $-8/3,-3/2,95/102,5/6$. At $29$
neither rise is admissible. Thus the four lines at $2,10,14,22$
are generated and stable under $U$. By Jacobi they form the
generated algebra with its bracket determined up to changing
the sign of $U$.

\proofstep{Why weight eighteen cannot occur alone.}
Suppose $b\ne0$. If $f=0$, apply rows $2,6,10$ at $(18,18)$
to $b$, replacing $v$ as above. Solve for $a^2 b,E^*Eb$ and
the return via $26$ (determinant $172040/15379$).
This gives $a^2=61178/41055$, $E^*Eb=9295b/13294$.
Put $c=Eb\ne0$. Row $6$ from $18$ to $14$ gives $D^*c=0$.
Combine rows $6,10$ at $(18,22)$ on $b$ with multipliers $5,33$,
obtaining $Vc=-71ac$. At $(22,22)$ on $c$ combine $2,6,10$
with $131/1134,20/27,1$. The residual is $-1666c/9$, impossible.
In these combinations the coefficients at $26,30$ vanish.
At $29$ omit both paths, at $31$ omit that through $30$.
The retained coefficients and the multipliers are defined
in each case.

\proofstep{When both weights occur.}
Thus $f\ne0$. Combine rows $2,6,10$ at $(18,18)$ with
$4689,27160,30114$, obtaining
\[
 C_1bb^*+C_2SS^*+C_3 T^2=70335 I+30114aT,\qquad
 C=(35585/2,2659020/187,-21042/11).
\]
Commuting with $T$ gives $-24310((Sf)b^*-b(Sf)^*)=0$.
Evaluate on any $x$ with $b^*x=1$. Thus $Sf=tb$ without dividing
by $v$, and $Tb=\tau b$, $\tau=-11a/26+40t/17$.
Compute $S^*Sf,TSf$ in two ways and apply the last display to $b$.
The three vanishing polynomials are
\[
 P=c_2-tc_1,\quad Q=t(\tau-4477\lambda/1020+44a/5)-121u/26,\quad
 Z=C_1v+C_2tc_1+C_3\tau^2-70335-30114a\tau .
\]
Put $X=Q-341P/10$, $h=2244a-1859\lambda+1040t$.
Expansion gives
\[
\begin{aligned}
 h(94622a+197483\lambda-69680t)
 &=(-14374434932P+347633Z)/105-15896816Q,\\
 7(240t-319\lambda)h/26838240&=P+7X/253+33/92.
\end{aligned}
\]
Thus $h\ne0$. Eliminating $a$ in $X$ yields
$-91(77\lambda-30t)(1925\lambda+1392t)/77418=0$.
On the two lines $P$ becomes $3(225t^2-18634)/155848$ and
$3(562432t^2-221375)/1851500$, respectively.
The first gives $u=0$, $\lambda^2=88/7$, differing from the
isotropic value by the unit $784/55$. The second gives
\begin{equation}\label{eq:cubicU}
 \begin{gathered}
 t^2=221375/562432,\quad a=99424t/44275,\quad
 (u,v)=(122451/59488,1750329/328900),\\
 [U,f]_{11}=uU,\qquad [U,f]_{15}=-1392tf/1925,\qquad [U,f]_{19}=tb .
 \end{gathered}
\end{equation}
All divisions so far in weight ten are by units for $p\ge29$.

\subsection{From the first brackets to the generated algebra}

For the moment $G_2,F_4,E_7$ name the three sets of bracket data
just obtained, in the order $f=b=0$, $f\ne0$ with $b=0$, and
$b\ne0$. The identification with the principal models comes
after the complement test. For $G_2,F_4$ set $t=a$. To treat the
two longer cases together, include the following conditional
$E_8$ data at $p\ge41$, $m=14$, $m_{11}=0$.
\[
 \begin{gathered}
 B_{18}=0,\quad t^2=8658/377245,\quad a=68153t/8658,\\
 [U,B_{22}]_{15}=(929798/492765)U,\qquad [U,B_{22}]_{23}=tB_{22},
 \end{gathered}
\]
with $[U,B_{22}]_{11}=[U,B_{22}]_{19}=0$. These are hypotheses
on brackets, to be verified in Section~\ref{cons:residual}.
In order $G_2,F_4,E_7,E_8$ let $\mathcal R$ consist of
$2,6,\ldots,2m-2$ omitting respectively nothing, $14$, $14,18$,
or $22,26$. Thus $B_r$ for $r\in\mathcal R$ is zero except
at $2,m$. The four values of $t^2$ are units, whereas $a$ can
vanish, for instance for $E_8$ at $211$.
\begin{lemma}[Comparison by increasing paths]\label{lem:gramstep}\label{thm:uniforme8maximality}
Suppose two simple linearly reductive algebras satisfy the same
$E_7$ or $E_8$ initial data. After matching the signs of $t$,
the two copies of $U$ generate isomorphic based subalgebras.
\end{lemma}
\begin{proof}
In the direct sum take the pair of generators. Its bracket with
itself contains the diagonal anchor since $B_2=\kappa_m$ in both factors. From that line let $P_j$ be
the span of all paths of strictly increasing weights to $j$, using
the paired multiplicity maps $U_{ab}$. The first rise is a nonzero
multiple of the paired generator. Every path lies in the algebra
it generates. Conversely, stability under generator steps suffices
since Jacobi expresses every bracket as a sum of iterated actions
of generators. We prove this stability below.

Each projection of the generated algebra surjects onto a simple algebra by
Corollary~\ref{cor:subalgebras}. A nonzero kernel of one projection
would map onto a nonzero ideal of the other image, hence onto all
of it. There would then be an anchor line supported in just one
factor. Only the initial diagonal line can end at weight two. Thus both projections are injective.

\proofstep{Separation by vanishing order.}
The remaining task is stability. Every rise already preserves the
span of increasing paths. To deal with a final fall or a step
at the same weight, we use Jacobi to separate paths according
to their intermediate weights.
Let $14\le i\le j$, both $2\bmod4$, with $j-i<m$.
On rows $\mathcal R$ the admissible columns $s=j,j+4,\ldots,i+m-2$
of $J_{ij}$ are independent after omitting $s=j$ when $i=j$,
when $m=14$ and $(i,j)=(14,22)$, or when $m=10$, $j=i+4$ and
$F(i)=i^2-21i+48=0$ in $k$.

Put $d=(j-i)/2$, $k'=m-d$, $R=(k'-4)/2$.
After the diagonal omission the possible columns have
$q=(m+i-s)/2$ positive odd,
$q\le Q=m/2-\max(d,2)$ and $p\ge i+m+d-q+2$.
Hence for a nonempty block all rows $r=2d+2,2d+6,\ldots,2m-10$
survive, since $Q\le5$.

In four slots of degrees $m,m,i,j$ set
$u=[12][34]$, $x=[14][23]/u$,
$A=[14]^d[24]^d[34]^{i-k'}$.
After factoring out $Au^{k'}$ the rows span
\[
 f_h(x)=(1+2x)x^h(1+x)^h,\qquad 0\le h<R.
\]
Indeed bend the output to obtain
$(I_r^{mm}\otimes I_r^{ij})I_0^{rr}$. With $\rho=r/2-d$,
polarizing the $r$ determinants gives after division
\[
 \binom r\rho^{-1}\sum_l
 \binom{r/2}l\binom{r/2}{\rho-l}(1+x)^l x^{\rho-l},
 \qquad [13][24]=u(1+x).
\]
These polynomials are monic of degrees $1,3,\ldots,k'-5$ and odd
under $x\mapsto-1-x$, proving the claim.

Up to column units the projection at $q$ is, with falling factorials,
\[
 D_q(x^l)=(-1)^{q-l}(q)_{\underline l}(m+i-q+1)_{\underline l}
 (k'-l)_{\underline{q-l}}(i-l)_{\underline{q-l}}
\]
for $l\le q$, zero otherwise. Indeed set slots $1,4$ to
$(1,0),(0,1)$ and apply the $q$th transvectant in $2,3$ at $(1,1)$.
Bending the output changes the normalization of each row by a unit.
For a surviving column the projection leaves the invariant line for
$(m,s,j)$. Its determinant monomial evaluates to a unit at the three
chosen points. Thus this evaluation rescales each column by a unit,
which preserves independence. On
$[23]^l X_2^dY_2^{k'-l}X_3^{i-l}$ each determinant removed
contributes $q(m+i-q+1)$ by the product rule, then $q$ drops by
one and both degrees drop by one.

Thus $f_q$ separates columns $q<R$ triangularly.
For $d=0,4$ the last column $Q=R$ is tested by $f_{Q-1}$.
The ratio $D_Q(f_{Q-1})/D_Q(x^Q)$ equals
\[
 Q+1-\frac{(k'-Q+1)(i-Q+1)}{m+i-2Q+2}.
\]
Its numerator is $-4(i-c)$ with $c=10,19,5,14$
for $(d,m)=(0,10),(0,14),(4,10),(4,14)$ respectively,
giving only the stated $(14,22)$ omission. For $d=6$ already $Q<R$.

At $d=2$ take the polynomial columns $D_q$ for all odd $q\le Q$,
then retain the admissible subset. For $m=10$ the determinant is
$-96(i-10)(i+7)F(i)$, with $p\ge i+11$. For $m=14$ the minors on $f_h$ with
$h=1,2,3$ and $0,1,3$, divided by $-5760(i+7)(i+9)(i+10)(i+11)$,
are $(i+12)(i+14)G$ and $(i-10)H$, with
\[
 \begin{aligned}
 G&=2i^3-127i^2+2326i-11840,\\
 H&=64i^4-4063i^3+75182i^2-426608i+647808 .
 \end{aligned}
\]
Here all affine factors are units since $p\ge i+13$ and $i+14$ is even.
The only prime factors $\ge41$ of the resultant are $41,197$,
giving gcds $i+14,i-49$ respectively. Neither can vanish since
$i<p$ and $i\equiv2\bmod4$.

\proofstep{Straightening a path.}
Induct on $j$ to show that all steps from $P_j$ to weights
$l\le j$ land in $P_l$. Through $18$ this follows from the initial data.
In type $E_7$ the only increasing lines after the generator are
$f,b$, since $Sf=tb$. The returns are given by $u,v,S^*b$ and
the diagonal actions by $\lambda,\tau$. In type $E_8$ the rise
to $18$ is zero.

Suppose the last rise is $i\to j$. For a fall to $l<j$,
use \eqref{eq:excquad} from $i$ to $l$. Both endpoints are at least $14$ if present, since $j\ge22$,
steps have size at most $m-2$ and $W_{10}=0$ for $m=14$.
Also $|i-l|<m$. Order the endpoints by size. Any omitted column
is at $\max(i,l)<j$. On $P_i$ the left sides
for $r\in\mathcal R$ and all paths through $s<j$ land in $P_l$
by induction. The columns through $s\ge j$ are independent, so
each such path lands there separately. Now take $l=j$.
All terms through $s<j$ end with a rise. Thus the same argument
handles the diagonal $A_j=U_{jj}$ after the last rise, except
for the omitted columns. At $(14,22)$ use $A_{22}B_{22}=tB_{22}$.

\proofstep{The singular step.}
It remains to handle $E_7$ with $j=i+4$ and
$F(i)=i^2-21i+48=0$ in $k$. When the diagonal is present $p-i\ge11$. Thus $i\ge26$ and
$p-i\ge17$ by testing $i=14,18,22$ and $i=-11,-13,-15$.
Group the spanning paths of $P_i$ by the preceding rise $k\to i$.

If $k=i-4$, take $v\in P_k$, $w=U_{kj}v$.
We already know $A_jw\in P_j$ since $j-k=8$.
In rows $2,6,10$ from $j$ to itself on $w$, all paths
through lower weights land in $P_j$ by the fall just proved.
The determinant on $j,j+4,j+8$, reduced modulo $F$, is
\[
 \frac{-564480(17i-32)}
 {(i+6)(i+8)(i+10)^2(i+12)(i+14)}.
\]
Thus $A_j^2w\in P_j$. Apply $A_j$ to row $10$ from $k$ to $j$
on $v$. Only the path through $i$ remains to check, with
coefficient $160(i-6)(i-5)/((i+2)(i+3)(i+4))$.

If $k=i-8$, work modulo $P_j$. Among three-step paths from
$k$ to $j$ a final rise is settled by induction. A final diagonal
after steps $4,8$ is settled by the nonsingular last gap $8$.
The only possible final fall follows two rises of $8$. Thus the
remaining step sequences are $(8,4,0)$ and $(8,8,-4)$.
Use row $6$ from $i$ to $j$ after the first rise and the
weight-$14$ row of $[U,f]_{15}=\lambda f$ from $k$ to $j$.
Its right side lands in $P_j$ by the two-step formula for $f$.
The two columns are indexed by $s=j,j+4$, with entries
\[
 \begin{pmatrix}
 J_{ij}(6,s)\\
 \alpha(10,14,14;k,j;s)J_{ks}(14,i)
 +\alpha(14,10,14;k,j;i)J_{ij}(14,s)
 \end{pmatrix}.
\]
Omit the first summand at $s=j+4$ since $s-k=16$.
The determinant modulo $F$ is
\[
 \frac{560(11i-144)}{(i+2)(i+6)(i+8)(i+10)}.
\]
Both determinants are units, since
$17^2F(32/17)=3472$, $11^2F(144/11)=-6720$ and $p\ge43$.
This proves stability under the diagonal and completes the proof.
\end{proof}

\subsection{The orthogonal complement}

We now ask how the algebra generated by $U$ can act on a
complement. Take a simple summand of one sign. At its lowest
weight every downward arrow vanishes, and one can choose an
eigenvector for the diagonal arrow. We state the precise vanishing
conditions used below because in the $F_4$ case we will apply
the same argument a second time, above the lowest weight.
\begin{lemma}\label{lem:excminimum}
Let a based module supported on one residue class modulo four
carry the action of a generator with one of the four sets of
data above. At an even weight $n\ge8$ let $e\ne0$ be an eigenvector
of $U_{nn}$ killed by every lowering map out of $n$. Suppose
also that each three-step return through a weight below $n$
kills $e$. Then the data are $F_4$ and $n=8$.
\end{lemma}
\begin{proof}
If the diagonal is inadmissible so are all rises, contradicting
row $2$. Write $U_{nn}e=tze$, $A=a/t$, $T_0=t^2$.
We record the two-step returns on $e$ and the averages of each
three-step return with its reverse. Both are vectors in the
multiplicity space at $n$. For admissible steps to $i,j\ge n$ put
\[
 p_i=U_{in}U_{ni}e,\quad P_r=\sum_i J_{nn}(r,i)p_i,\qquad
 w_{ij}=(U_{jn}U_{ij}U_{ni}e+U_{in}U_{ji}U_{nj}e)/(2t).
\]
Use the ordered unknowns $e,ze,z^2e,z^3e$, then $p_i$ for
$i>n$, then $w_{ij}$ for $i\le j$ and $j>n$, in lexicographic
order. Drop inadmissible paths. The other terms are already known
since $p_n=T_0z^2e$ and $w_{nn}=T_0z^3e$.
Jacobi gives diagonal rows $D_r$ and mixed rows $C_{i-n,r}$,
taken in increasing index order.
\[
\begin{aligned}
 D_r:\quad &P_r=\delta_{r2}\kappa_m\kappa_n e+\delta_{rm}AT_0ze,\\
 C_{i-n,r}:\quad &\sum_j J_{ni}(r,j)w_{ij}=\delta_{rm}Ap_i
 \qquad(i>n).
\end{aligned}
\]
Here $r\in\mathcal R$. Follow each $D_r$ by $D_r^*$, replacing
$p_i$ by $w_{ni}$ and $z^j e$ by $z^{j+1}e$, i.e.\ applying
$(t^{-1}U_{nn}+zI)/2$. For $C$ compose the $n,i$ equation with
the arrow back, and the reverse equation with the arrow out,
then add and divide by $2t$. No form on the module is assumed.
Here $D_r^*$ denotes another equation. The mixed rows use
$J_{in}=J_{ni}$ and both directions of the commutator identity.

For $G_2,F_4,E_8$ these quadratic bracket relations suffice.
In $G_2$ even the additional vanishing at $14$ is unnecessary,
so use the same rows as for $F_4$.
Only $E_7$ uses the action of another bracket. Put $r_0=14$.
For $r=10,14,18$ sum over ordered pairs to get
\[
 H_r:\quad 2\sum_{i,j}\alpha(m,r_0,r;n,n;j)J_{nj}(r_0,i)w_{ij}
 = t^{-1}([U,B_{r_0}]_{r+1})_{nn}e .
\]
Indeed expand the commutator on $e$. Both orders add by the
interchange sign. Interchanging $i,j$ in the second gives
the first coefficient by \eqref{tech:eq:recoupling}, and averages
the two paths. The right side is $cze$ for $cU$, $cP_r$ for $ctB_r$.
Require the triangle $(r_0,n,j)$ for the indicated summand.

\proofstep{Checking the obstruction.}
Only four scalar moments $1,z,z^2,z^3$ occur. Each family of
Jacobi rows eliminates one group of return paths. We explain how
to keep this reduction valid in every characteristic, including
primes at which an intermediate pivot vanishes.

Applying any functional sending $e$ to $1$ gives a solution whose
first coordinates satisfy $q(x)=x_0x_2-x_1^2=0$. For any $l-1$
rows on $l$ columns, $q$ must vanish on their vector of signed
maximal minors. Indeed the vector either vanishes or spans the kernel.

Put $\delta=p-n$. For $(m,\delta)=(10,7),(14,9),(14,11)$
the rows $6$, $6$ and $6,10$ on the surviving returns $p_i$
have determinants $-21021/5,-1050192,6401539584/5$, respectively.
All are units, contradicting row $2$. Smaller gaps do not allow a
diagonal. Hence $\delta\ge m-1$.

\proofstep{Extending by zero.}
First take $n\ge10$, so the lower triangle bounds are the same as for large $n$.
A single matrix over $\mathbb Q(n)$ works up to the fusion boundary.
Form it with all upward steps and rows as for large $p$.
We claim that any solution extends to this matrix, specialized to $k$,
by setting every missing path variable to zero.

Indeed, by symmetry each coefficient needed has the form
$\alpha(a,m,r;n,n+j;n+u)$, with $a=m$ or $r_0$.
Put $h=(a+m+r)/2$, $D=(j+r)/2$, $E=(a+j+u)/2$, $G=(m+u)/2$.
In \eqref{tech:eq:recoupling} write $z=n+w$ and start at
$w=\max(D,E,G)$. The variable factorials combine as
\[
 \frac{(n+w+1)!}{(n+E+1)!}
 \frac{(n+D-r)!}{(n+w-h)!}
 \frac{(n+u+1)!}{(n+G+1)!}.
\]
The first two ratios are polynomials since $E\le w\le h+D-r$.
The second vanishes if $n+w<h$. The last divides by the factors
$n+u+2,\ldots,n+G+1$, units even on missing columns. Indeed for
$u=m-2$ only the even integer $n+m<2p$ occurs, and otherwise
$n+G+1<p$. All constant factorials are units.

On surviving paths $E\le\delta-2$. If the output triangle is
absent, $w\ge D\ge\delta-1$, so the first ratio contains $p$.
In $H_r$ a missing intermediate $r_0$-triangle therefore kills
the inner coefficient. If it survives but $r$ is missing the
outer coefficient vanishes. Missing mixed endpoints have only
zero path variables. This proves the claim.

Write $D$ for both copies of all diagonal rows and $C_j$ for
all mixed rows of step $j$. Write $D[18]$ for $D$ without the
two rows at $18$ and $D-r^*$ for $D$ without $D_r^*$.
If the diagonal tests alone leave a solution, compare the steps
to $n+4$ and then to $n+8$. This gives the same three row lists
in all types except $E_7$. There the shorter list of quadratic
rows leaves room for the $H$ rows.
\[
\begin{array}{c|lll}
 &\text{first}&\text{second}&\text{third}\\\hline
 G_2,F_4,E_8&D&D-2^*,C_4&D[18],C_4,C_8\\
 E_7&D,C_4,C_8,H_{10},H_{14}&D,C_4,C_8,H_{14},H_{18}
 &D,C_4,C_8,H_{10}
\end{array}
\]
For each list discard only columns identically zero over
$\mathbb Q(n)$ before specialization. The retained coordinates
still include the coefficient of $e$, which is $1$. Use determinants for square
matrices and $q$ on signed maximal minors for the last $E_7$
matrix, of size $10$ by $11$. All tests must vanish since the
first column survives.

\proofstep{Reduction to four columns.}
Here is a small determinant recipe for the table. Use the first
available rows of each indicated kind to eliminate the following
columns from all other rows, in order.
\[
\begin{array}{c|c|c}
\text{columns} &\text{rows}&\text{number at a time}\\ \hline
p_i,\ i>n&D^\circ&\le3\\
w_{ni},\ i>n&D^*&\le3\\
w_{ij},\ j\ge i,\ \text{for each }i>n\text{ in turn}&C_{i-n}&\le3
\end{array}
\]
Here $D^\circ,D^*$ denote unstarred and starred rows respectively.
The indicated pivots are
nonzero over $\mathbb Q(n)$. Just the scalar moments remain.
At each pivot multiply the determinant of the remaining block by the
pivot and the sign of its row and column moves. This reconstructs
the original determinant by expansion. For $q$ use the same pivots
on the three minors deleting one of the first three columns, then
apply $q$. Specialize only the reconstructed expressions.
In the reduced numerators retain the integer content. Divide by the
indicated common factors. Take the gcd of the resultants of the first
quotient with each remaining one, removing prime factors below $29$
or $41$ respectively.
\[
\begin{array}{c|c|c|c}
 &\text{common factor}&\text{quotient degrees}&\text{remaining gcd}\\\hline
 G_2&(n+12)(n+14)&7,8,12&1\\
 F_4&(n+18)(n+24)&8,8,13&1\\
 E_7&(n-9)(n+36)&14,14,28&1\\
 E_8&n+60&17,20,26&53\cdot59\cdot211^{17}
\end{array}
\]
The removed factors are units since $0<n-9<p$ and the remaining
factors are positive even integers below $2p$, with one possible
exception. If $n+60=2p$ in type $E_8$, then $p=41,43,47$.
The path through $n+12,n+12$ is absent. Delete its column.
At $n=-60$ the rows
$D-18^*,C_{4,6},C_{4,10},C_{4,14},C_{8,10},C_{8,14},C_{12,14}$
have determinant $28,41,19$ respectively in the corresponding fields.
Otherwise a common root forces $p$ to divide every resultant.
The common roots in $\mathbb F_p$ are $13$ at $53$, $11$ at
$59$, and $45,66,119,151$ at $211$, obtained by taking the gcd
also with $n^p-n$. Only $66$ is even.

\proofstep{One final test.}
Take the square system $D[18],C_4,C_8$ or, in $E_7$,
$D,C_4,C_8,H_{10},H_{14}$. Call the matrix $M$ and write $v$
for the signed maximal minors after removing its last row,
starting with positive sign. At $(p,n)=(211,66)$ in $E_8$
we get $(v_0,v_1,v_2)=(208,0,194)$, so $q(v)=51\ne0$.

Exactly the same test works at $n=8$. The rows omitted in forming
$M$ include every row that would violate a lower triangle bound.
All upper bounds hold. In $G_2$ the determinant is a unit. For
$E_7,E_8$ the absolute numerators of $\det M,q(v)$ after stripping
primes below $29,41$ respectively are
\[
 (85013,117854333),\qquad
 (61679731,571144487847944687).
\]
Each pair is coprime. In $F_4$ remove row $D_2^*$ and the first
column. The determinant is a unit. In the displayed order of unknowns,
with increasing indices, substitution gives the unique solution
as $e$ times
\[
 (1,z,z^2,z^3,0,54/13,0,54z/13,0,0,16929/2366),\qquad z=187/28 .
\]
\end{proof}

\begin{corollary}\label{prop:exceptionalmodules}
A simple based module in $\D$ over the generated algebra, supported
in one weight class modulo four and avoiding $L_1,L_3,L_5,L_7$,
is possible only for the $F_4$ data. It is then
unique with object $L_9\oplus L_{17}$.
\end{corollary}
\begin{proof}
Take a diagonal eigenvector at the least weight. Both vanishing
hypotheses are automatic. Put $y=U_{8,12}e$, $h=U_{8,16}e$.
From $8$ to $12$ use rows $6,10$, and to $16$ use $10,18$.
Solving on paths via $12,16$ (determinants $4/9,100/51$) gives
\[
 U_{12,12}y=-22ay,\quad U_{16,12}h\in ky,\quad
 U_{12,16}y=0,\quad U_{16,16}h=627ah/364 .
\]
The return vector above gives $U_{12,8}y=p_{12}=0$ and
$U_{16,8}h=54e/13$. If $y\ne0$, it is an eigenvector at $12$.
A three-step return through a lower weight must visit $8$.
It kills $y$ if it starts with a fall or a diagonal step.
If it starts with a rise, it must go through $16$, since the
drop from $20$ to $8$ is too large. But $U_{12,16}y=0$.
Lemma~\ref{lem:excminimum} at $12$ now forces $y=0$.

From $8$ to $20,24$ only the paths through $16$ remain.
Their coefficients in row $18$ are $160/153,10/9$, so both
rises kill $h$. The lines $ke,kh$ are stable under the generator
and therefore span the simple module.
\end{proof}

\subsection{Recognition}
Take any one of the four sets of initial data. Let $K$ be the
subalgebra generated by $U$. It is simple, nondegenerate and
contains the anchor by Corollary~\ref{cor:subalgebras}. Since
$\theta$ fixes $K$ pointwise, both signs of $K^\perp$ are based
$K$-modules. We may take a simple summand of either sign by
linear reductivity. The positive part avoids $L_1,L_3,L_5,L_7$.
By Corollary~\ref{prop:exceptionalmodules} the only candidate
is $L_9\oplus L_{17}$, which has negative sign. Thus
$K=\g^\theta$. If $m_5=0$, the same test on the negative part
leaves just this candidate, and only for the $F_4$ data.

\begin{theorem}\label{thm:l11generatedcore}\label{thm:uniformf4e7containment}\label{cor:uniforml11sector}
Let $p\ge29$, $m_7=0$ and $m_{11}>0$. Then $L_{11}$ generates
$G_2$ if $f=b=0$, $F_4$ if $f\ne0$ and $b=0$, and $E_7$ if
$b\ne0$. If also $m_5=0$ these are the only possibilities for
$\g$, with the additional possibility $F_4\subset E_6$.
\end{theorem}
\begin{proof}
Use the principal models of Proposition~\ref{cons:principalallmodules}
in this order. The two-line case is $G_2$ by its determined
action. The complement argument using only the $G_2$ data
excludes a proper $G_2$ when $m_5=0$. Thus principal $F_4$,
which lacks $L_{19}$, has $f\ne0$, and its four determined
lines identify the second case. Over $F_4$ only a negative
complement is possible by Corollary~\ref{prop:exceptionalmodules}.
Thus principal $E_7$, fixed pointwise and containing $L_{19}$,
cannot be in either earlier case. Its weights by \eqref{cons:folding} are
$2,10,14,18,22,26,34$, omitting $22,34$ at $29$ and $26,34$
at $31$. The complement test shows that its generator gives the full model.
Negating $U$ preserves $f,b$ and negates $t$ in $Sf=tb$. Match $t$
this way, even at $239$ where $a=0$.
Lemma~\ref{lem:gramstep} now identifies the two generated algebras.
Finally over $F_4$ a nonzero complement is the entire negative
part, hence simple with unique extension bracket by
Theorem~\ref{tech:thm:canonicalinvolution} and
Corollary~\ref{tech:cor:symmetricextensionuniqueness}.
The model $E_6$ has fixed labels $3,11,15,23$ and negative labels
$9,17$ by folding. Its $L_{11}$ therefore generates $F_4$ by
the first two cases. This recovers the generation and inclusion of
\cite[proof of Theorem~3.7]{Newton} in this range.
\end{proof}

\subsection{Excluding the extra bracket at weight fourteen}

Suppose instead that weight ten is missing. At weight fourteen
the extra output that would prevent comparison with $E_8$ has
weight eighteen. The following argument eliminates it before any
model is used. In particular we cannot yet assume a multiplicity
bound on the output spaces.
\begin{theorem}\label{tech:thm:l15zero19}
If $p\ge37$, $m_7=m_{11}=0$ and $m_{15}>0$, the unique
$L_{15}$ has $[L_{15},L_{15}]_{19}=0$.
\end{theorem}
\begin{proof}
Take $m=14$, $(B_{18},B_{22},B_{26})=(f,b,c)$ with squared
norms $u,v,w$. On $A=W_{18},B=W_{22},C=W_{26}$ let the diagonal
maps be $R,X,Y$, and the raising maps $S:A\to B$, $T:A\to C$,
$Q:B\to C$. The plan is to obtain operator identities on $A$
and $B$ without any rank assumption. If $f\ne0$, the first
identity makes it an eigenvector. The remaining identities will
then impose incompatible equations on its eigenvalue and $a$.
We use \eqref{eq:excquad} throughout. All triangle sums are at most $70$.

At $(18,18)$ use rows $2,6,10,14$ with right side
$(20I,0,0,aR)^{\mathsf T}$ and columns $14,18,22,26,30$.
Solve on all columns except $18$ (determinant $-2783/3744$).
Thus $ff^*$ is polynomial in $R$. For $f\ne0$, again $Rf=\lambda f$.
Applying the solution to $f$ gives $u,q$ with $S^*Sf=qf$.
Row $22$ on these same products gives $[b,f]_{19}=\pi f$.
The three-$U$ equations
\begin{align}
 (J_{14,14}-I)_{2,6}^{2,14,18,22,26}
 (16,a^2,u,v,w)^{\mathsf T}&=0,\label{eq:quarticU}\\
 (J_{14,18}-I)_{6,10}^{14,18,22,26}
 (af,Rf,S^*b,T^*c)^{\mathsf T}&=0\label{eq:threeUA}
\end{align}
use subscripts for rows and superscripts for columns.
Solve the last two columns (determinants $11,3$), giving
$v,w$ and $S^*b=\chi f$.

At $(18,22)$ solve rows $6,10,14$ on columns $22,26,30$
(determinant $-68/273$), then read rows $18,22$. Define the
coefficients by collecting $bf^*,SR,aS$ in these three outputs,
so $d_1(R)$ and $d_3(R)$ are linear combinations of $R$ and $aI$.
\[
 XS=S(\alpha_0 R+\beta_0 a)+\gamma bf^*,\qquad
 [f,-]_{23}|_A=d_0bf^*+Sd_1(R),\qquad
 [b,-]_{23}|_A=d_2bf^*+Sd_3(R).
\]

At $(22,22)$ use rows $2,6,10,14,18$, columns $C_s$ of $J$ for
$s=14,18,\ldots,34$, and residual column $Z$ (right side of
\eqref{eq:excquad} minus left). Expand
$-17136\det(C_{26},C_{30},C_{34},Z)$ on the first four rows and
$17136\det(C_{22},C_{26},C_{30},C_{34},Z)$ on all five, each
along $Z$. These linear combinations eliminate the last three
paths. The first leaves $bb^*,SS^*,X^2$ and the second eliminates
$X^2$ as well. Write $F=[f,-]_{23}|_B$, defining constants by
\begin{align}
 K&=Lbb^*+MSS^*+NX^2-DI-JaX=0,\label{eq:BonB}\\
 H&=I_0I+I_1bb^*+I_2SS^*+I_3aX-NF=0.\label{eq:FonB}
\end{align}
Here $J$ in \eqref{eq:BonB} is a scalar coefficient.
For instance $L=37117353/374$, $I_1=-3891276/187$ and
$N=-87818/39$. Neither equation divides by $N$. They hold
on the whole space even when $f=0$.

Suppose $f\ne0$. Pair $[f,x]_{23}$ with $b$ for arbitrary $x\in A$.
By symmetry this equals $(x,[b,f]_{19})=\pi(x,f)$. Comparing
the two functionals on $A$ uses only $f^*\ne0$ and gives
$P_1=\pi-d_0v-d_1(\lambda)\chi=0$. Put
$e=Sf$, $\eta=\alpha_0\lambda+\beta_0a$, $y=\eta\chi+\gamma v$.
For two more polynomials $P_2,P_3$ take the coefficients of $f$
in $S^*Ke,S^*Hb$ respectively, using
\[
 Xe=\eta e+\gamma ub,\quad S^*e=qf,\quad S^*Xb=yf,\qquad
 Fb=d_2ub+d_3(\lambda)e.
\]
For $P_4$ take $N\gamma(b,Hb)$ minus $I_3a$ times the coefficient
of $f$ in $S^*Kb$. The term $(b,Xb)$ cancels since
$S^*X^2b=(\eta y+\gamma(b,Xb))f$ by adjunction.

All four polynomials in $a,\lambda$ vanish. Dividing $P_1$
by its leading coefficient $-1275/11132$ in $\lambda$ gives
$\lambda^2-693a\lambda/34+27830a^2/289-26312/175$.
Reduce $P_2,aP_3,\lambda P_3,P_4$ by this monic polynomial.
The remainders are linear in $a^2,a\lambda,1$. The gcd of the
reduced numerators of the four maximal minors of this coefficient
matrix is $2^6\cdot3^8\cdot19^2$, with all denominators prime to $p$.
Thus it cannot kill $(a^2,a\lambda,1)^{\mathsf T}$.
\end{proof}

\section{Recognition when \texorpdfstring{$L_{11}$}{L11} is absent}\label{cons:residual}

Let $\g$ be simple linearly reductive with $p\ge13$ and $m_7=0$.
For the trace calculations we use the Killing form itself,
$B(u,v)=\tr(\operatorname{ad}u\,\operatorname{ad}v)$. Write $d=\dim\g$
for the categorical dimension, nonzero in $k$ by
Proposition~\ref{prop:trace}. We call $D_{(p-1)/2}$ the
\emph{terminal algebra}. Its object is $\s\oplus L_{p-2}$
by \eqref{cons:folding}.

When $L_5,L_{11}$ are absent as well, we will show that every
example beyond the anchor and the terminal algebra has dimension
$248$ in $k$. This congruence alone cannot identify a Lie algebra.
A second trace identity forces a copy of $L_{15}$ for $p\ge41$.
Its first brackets then allow the comparison with $E_8$.

\subsection{Two free arguments}

An invariant trace evaluated at one argument is a scalar polynomial.
Keeping two arguments free makes it a symmetric bilinear form,
hence an operator to which we can apply an eigenvalue test.

Use $B$ to identify $u\otimes v$ with $uB(v,-)$ in
$\underline{\End}(\g)$. Put $A_u=\operatorname{ad}u$, $X=A_x$,
$P=x\otimes x$ and $q=B(x,x)$. The letters $e_i,e^i$ below denote
the paired legs of $B^{-1}$, so summation means contraction.
We use two expressions for the same operator $D$ on endomorphisms,
\[
 D(u\otimes v)=A_uA_v,\qquad D(M)=\sum_i A_{e_i}M A_{e^i}.
\]
Indeed on $u\otimes v$ the second formula sends $w$ to
$[[w,v],u]=[u,[v,w]]$ by invariance.
Thus $D$ is equivariant, self-adjoint for trace and commutes with
transpose. The adjoint Casimir $D(I)=I$ by simplicity and trace.
On skew operators $D$ takes values in $\operatorname{ad}\g$ by
Jacobi, and $D(A_y)=\frac12\sum_i A_{[[y,e_i],e^i]}=A_y/2$.

Let $T_j$ be the symmetric $j$-linear form with diagonal value
$\tr X^j$, and write $x^j$ in its argument list for $j$ copies of $x$.
These traces are invariant since the trace of a commutator vanishes.
The Killing form spans the invariant quadratics. Thus by
Theorem~\ref{tech:thm:CI}, $T_j(x^j)=c_jq^{j/2}$ for $j=2,4$,
also for $j=6$ if $m_5=m_{11}=0$, and for $j=8$ if moreover
$m_{15}=0$ and $p\ge17$. In each of these degrees the only
available monomial is the indicated power of the quadratic.
For example, in degree eight the absent generator degrees are
$3,4,6,8$, so neither $5$ nor $7$ can contribute. The first
relation has degree at least $(p+3)/2$. In each case
\[
 D(X^{j-1})=\tfrac12 c_j q^{j/2-1}X,
\]
as pairing against $A_y$ gives $\tfrac12 T_j(y,x^{j-1})$
and $B$ is nondegenerate on the adjoint image.

For $n=j-2>0$ put $H_l=(-1)^lX^lD(X^{n-l})$. These operators are
symmetric since $D(X^i)$ commutes with $X$ by equivariance. Define
the symmetric operator $R_n$ by leaving two arguments free. Cyclicity gives
\[
 (n+1)T_{n+2}(u,u,x^n)
 =\sum_{i=0}^n\tr(A_uX^iA_uX^{n-i})=B(u,R_nu).
\]
The terms $i,n-i$ agree. For $i\le n/2$, moving $X^i$ past the second $A_u$ by
$[X,A_u]=A_{Xu}$ replaces term $i$ by
$\sum_l\binom il B(u,H_lu)$. Indeed
\[
 \tr(A_u A_{X^lu}X^{n-l})
  =\tr((u\otimes X^lu)D(X^{n-l}))=B(u,H_lu),
\]
where moving $X^l$ to the other leg contributes $(-1)^l$.
The coefficient of $H_l$ is therefore the coefficient of $t^l$ in
$2\sum_{i=0}^{n/2-1}(1+t)^i+(1+t)^{n/2}$.
The rows for $R_2,R_4,R_6$ on successive $H_l$ are
$(3,1),(5,4,1),(7,9,5,1)$. Polarizing the quadratic powers gives
$R_n=c_{n+2}(q^{n/2}I+nq^{n/2-1}P)$. All calculations concern
polarized morphisms in degrees below $p$.

The first row gives $3D(X^2)-X^2/2=c_4(qI+2P)$.
Since $D(P)=X^2$, polarizing in $P$ and then taking $M=I$
gives on symmetric operators
\begin{equation}\label{cons:square-relation}
 3D^2(M)-D(M)/2=c_4(2M+\tr(M)I),\qquad c_4(d+2)=5/2
\end{equation}
so $d+2\ne0$. For the quartic trace see \cite{OkuboQuartic},
for the quadratic relation \cite[\S17.1]{Cvitanovic}, \cite{MST},
and for higher traces \cite{VRV}.

When we restrict to the highest summand of $S^n\s$, a multiple
of $q$ vanishes because it factors through $S^{n-2}\s$.
We may therefore work modulo such multiples. In the row for
$n=4$ when $m_5=m_{11}=0$, and for $n=6$ under the additional
degree-eight hypotheses, odd $l$ drop out since $n-l\ge3$ for
$l\le n/2$. Using $XP=0$ gives successively
\[
 5D(X^4)\equiv-X^2D(X^2)\equiv-X^4/6,\qquad
 7D(X^6)\equiv-5X^2D(X^4)\equiv X^6/6.
\]

We first apply the quadratic identity to the two eigenspaces
of an involution. This will control the dimension of a possible
extension at the smaller primes.
\begin{proposition}\label{cons:symmetric-pair}
For any nonidentity Lie involution the dimension $H$ of its
fixed algebra satisfies
\begin{equation}\label{cons:fixed-dimension}
 10H^2-11(d+2)H+3d(d+2)=0.
\end{equation}
\end{proposition}
\begin{proof}
The involution fixes the anchor, so the fixed algebra is
simple linearly reductive and $H\ne0$. For its orthogonal projector
$E$, $D(E)$ preserves both parts by equivariance and is scalar
on the fixed algebra by Casimir invariance. For $x$ in the negative
part, $X$ interchanges the parts, so
$B(x,D(E)x)=\tr(EX^2)=q/2$ by cyclicity. Thus $D(E)$ acts by
$1/2$ there by polarization
(cf.~\cite{PanyushevIsotropy}). Since $\tr D(E)=H$, its scalar on
the fixed algebra is $(3H-d)/(2H)$. Thus $E-(H/d)I$ is a nonzero
traceless eigenvector of $D$ with eigenvalue $1-d/(2H)$.
Substitute in \eqref{cons:square-relation} and cancel $d$.
\end{proof}

\begin{theorem}\label{tech:thm:no11dimension}\label{tech:thm:no11no15dimension}
If $m_5=m_7=m_{11}=0$, then $\g$ is $A_1$, $D_{(p-1)/2}$, or
has $d=248$ in $k$. For $p\ge17$, $p\ne37$, if also $m_{15}=0$,
only the first two algebras occur.
\end{theorem}
\begin{proof}
Restrict $X^n$ for $n=4$, then $6$ under the extra hypotheses,
to $L_{2n+1}\subset S^n\s$. Its trace and all multiples of $q$
vanish there, the latter by factoring through $S^{n-2}\s$.
If the fourth power is nonzero there, its image has eigenvalue
$-1/30$. Substitution in \eqref{cons:square-relation} gives
$5/(3(d+2))=1/150$, hence $d=248$ in $k$. This proves the
first assertion in this case.
For the second, at $d=248$ the roots in \eqref{cons:square-relation}
on traceless symmetric operators are $-1/30,1/5$. Their differences from
$1/42$ are $-2/35,37/210$, forcing the sixth power to vanish there.
This only tests a polynomial equation on an image, with no
diagonalizability assumption.

It remains to handle a vanishing restriction for $n=4$ or $6$.
This excludes every constituent $L_i$ with $n<i<p-n$.
Indeed tensor by $\eps$ if needed to test the same anchor action
on $L_j$ for $j=\min(i,p-i)>n$,
since the anchor kills $\eps$.
Both $S^nV_2$ and $V_{j-1}\otimes V_{j-1}^*$ have highest weights at most
$p-3$, hence semisimplification is faithful here
\cite[Lemmas~1.1(a), 1.3]{DotyHenke}. The highest vector $e^n$
acts by the $n$th power of the raising operator, which
on the lowest monomial has coefficient $(j-1)\cdots(j-n)\ne0$.

By evenness, besides $\s$ only labels $p-2,p-4$ and possibly $p-6$ remain.
Their sum $M$ brackets into $\s$ by fusion since products reach
at most $7$ or $11$, respectively. The overlap at $17$ is $11$,
already absent. If $M=0$ we have $A_1$. Otherwise negating $M$
gives an involution, so
$M$ is simple over the anchor by Theorem~\ref{tech:thm:canonicalinvolution}
and simple as an object by naturality of the anchor action.
At $H=3$ equation~\eqref{cons:fixed-dimension} gives
$(d-1)(d-8)=0$. Of $1,-1,-3$ only $1$ works. Hence $M=L_{p-2}$.
Its alternating square is $\s$, so the nonzero bracket is unique
up to scaling $M$, realized by $D_{(p-1)/2}$ by \eqref{cons:folding}.
\end{proof}

\subsection{The first brackets of \texorpdfstring{$E_8$}{E8}}

At $37$ the eigenvalue test for the sixth power fails.
Section~\ref{sec:boundaryguide} treats this prime using only the
dimension test and the multiplicity bounds. In particular, applied
to the fixed algebra, which retains all copies of $L_{15}$ and has
no $L_5$, that calculation will exclude $L_{15}$ when $m_7=m_{11}=0$.

Now let $p\ge41$, $m_7=m_{11}=0$ and $m_{15}>0$.
Return to the invariant form scaled to $P_0^{22}$ on the anchor
and to the notation of Theorem~\ref{tech:thm:l15zero19} with $m=14$.
We have $f=B_{18}=0$, $b=B_{22}$, $c=B_{26}$, and
$X=U_{22,22}$ again denotes a diagonal action. In particular
$u=(f,f)=0$ and $F=[f,-]_{23}|_B=0$. We use only those equations
on whole multiplicity spaces whose derivation requires no choice
of an eigenvalue for $f$. They follow from \eqref{eq:excquad}.
The next lemma supplies the data used
conditionally in Section~\ref{cons:exceptional}.

\begin{lemma}\label{lem:jointinitial}
For a unit vector $U$ at $L_{15}$ there is a scalar $t$ with
\begin{equation}\label{eq:eightseed}
 t^2=T_0=\frac{8658}{377245},\qquad a=A_0t,\quad
 A_0=\frac{68153}{8658},\qquad Xb=tb.
\end{equation}
\end{lemma}
\begin{proof}
Put $v=(b,b)$ and $w=(c,c)$. Equations~\eqref{eq:quarticU}
and~\eqref{eq:threeUA} give
\[
 v=444a^2/323-68/1001,\quad w=14976a^2/2975-3468/1925,\quad
 S^*b=T^*c=0.
\]
For three $U$ inputs the rows $(d,r)=(22,10),(26,14),(30,18)$
of $J_{14,d}-I$ give
\[
 Q^*c=\rho ab+\sigma Xb,\quad Yc=\tau ac+\xi Qb,\quad
 U_{26,30}c=\tfrac{12}5 U_{22,30}b,
\]
with $(\rho,\sigma,\tau,\xi)=(312/323,16/25,-116/323,77/50)$.

Suppose $b\ne0$. The identity $XS=S(\alpha_0 R+\beta_0 aI)$ and
its adjoint show that $X$ commutes with $SS^*$. Taking commutators
with $X$ in \eqref{eq:BonB} and \eqref{eq:FonB} now gives
$[X,bb^*]=0$, since the two $bb^*$ coefficients have numerators
$37117353,-3891276$ with gcd $3$. Thus $X$ preserves $\im(bb^*)=kb$ even
when $v=0$. Write $Xb=tb$ and $\omega=\rho a+\sigma t$.

In $J_{22,26}$ take rows $6,10,14,18$ and columns $14,18,22,26,30,34$.
Solve on the last four columns (determinant $-76/663$). Modulo
multiples of $TS^*$ the first two products are
\[
 QX=\alpha' aQ+\beta' cb^*,\qquad YQ=\gamma'aQ+\delta' cb^*.
\]
Use $cb^*$ in column $14$ and $aQ$ on the right in row $14$ only.
This yields
\[
 (\alpha',\beta',\gamma',\delta')
 =\left(\frac{290121}{20672},-\frac{879151}{227392},
 \frac{402907}{3800},-\frac{3688951}{125400}\right).
\]
The omitted path kills $b$ and its adjoint kills $c$. Applying
the adjoint of the second identity to $c$ gives $Q^*Qb=q'b$,
where $q'=((\gamma'-\tau)a\omega+\delta'w)/\xi$, since $Q^*c=\omega b$.

Use \eqref{eq:FonB} on $b$, the adjoint of the first identity on
$c$, and $Q^*$ applied to the first identity on $b$. Cancelling
$b$ gives
\[
 G_1=I_0+I_1v+I_3at=0,\quad G_2=(t-\alpha'a)\omega-\beta'w=0,
 \quad G_3=(t-\alpha'a)q'-\beta'v\omega=0 .
\]
For reproducibility, expand $aG_1,tG_1,aG_2,G_3$ in
$a^3,a^2t,at^2,a,t$. A rational row combination gives
$a-A_0t$, with coefficients
\[
 \frac{247232635}{362554714368},\quad-\frac{11213}{105230664},
 \quad\frac{599719019}{52363584},\quad-\frac{1506871}{13090896}.
\]
At $a=A_0t$ the multipliers of $377245t^2-8658$ in $G_1,G_2$
are $-27437596/6441435,164237/204151200$, with coprime numerators.
All denominators above have prime factors below $41$. This proves
\eqref{eq:eightseed} even at $211$, where $A_0=0$.

If $b=0$, then $v=0$ gives $a^2=5491/111111$ and
$w=-14076/9065\ne0$, so $c\ne0$. The paths through
$18,22,30$ vanish on $c$ since $T^*c=Q^*c=U_{26,30}c=0$
by the preceding equations with $b=0$. Also $Yc=\tau ac$.
Writing $J_s$ for column
$s$ of $J_{26,26}$ on rows $2,6,10$, the only unknown products
go through $34,38$. Therefore
\[
 0=\det[J_{34},J_{38},wJ_{14}+\tau^2 a^2J_{26}-(28,0,0)^{\mathsf T}]
   =-318975408/4387955 .
\]
All triangles survive since their sums are at most $78$. The only
possible prime is $41$, where $A_0\ne0$ and $a^2=A_0^2T_0$.
Take $t=a/A_0$.
\end{proof}

\begin{theorem}\label{tech:thm:l15e8core}\label{thm:uniforml15sector}
For $p\ge41$ with $m_7=m_{11}=0$ and $m_{15}>0$,
$L_{15}$ generates principal $E_8$.
If also $m_5=0$ then $\g=E_8$.
\end{theorem}
\begin{proof}
For $B_{22}=b$, the coefficients of $[U,b]$ at weights
$10,14,18,22$ are $0,vU,0,tb$ by $m_{11}=0$, adjunction,
$S^*b=0$ and \eqref{eq:eightseed}. Substitution gives
$v=929798/492765$ and $w=470764/87875$. At $41$ and $43$
respectively a norm vanishes, which by itself gives no vanishing
of the corresponding vector. The principal image satisfies
the same hypotheses by Proposition~\ref{cons:principalallmodules}
and \eqref{cons:folding}. Folding the exponents
$1,7,11,13,17,19,23,29$ gives the following objects.
\[
\begin{array}{c|l}
 p&\text{object of the generated core}\\ \hline
 41&L_3+L_{15}+L_{27}+L_{39}\\
 43&L_3+L_{15}+L_{23}+L_{35}\\
 47&L_3+L_{15}+L_{23}+L_{27}+L_{39}\\
 53&L_3+L_{15}+L_{23}+L_{27}+L_{35}+L_{39}\\
 59&L_3+L_{15}+L_{23}+L_{27}+L_{35}+L_{39}+L_{47}\\
 p\ge61&L_3+L_{15}+L_{23}+L_{27}+L_{35}+L_{39}+L_{47}+L_{59}
\end{array}
\]
Thus the model is fixed pointwise and contains $L_{15}$.
Choose the signs of the two generators to match $t$. Negating
$U$ negates $t$ and $a$ together, even when $a=0$ at $211$.
Lemma~\ref{lem:gramstep} identifies the generated algebras even
when a comparison space vanishes at $41$ or $43$.
For every $p\ge41$, in both the model and the given algebra,
the generated algebra is the entire fixed part by
Corollary~\ref{prop:exceptionalmodules}. Thus the generated
algebra is the model. If $m_5=0$, the same corollary excludes
a negative complement in $\g$.
\end{proof}

\section{Realizations and the choice of representatives}\label{cons:existenceboundary}

There are two things left to check before we can use the table in
Section~\ref{sec:factorlist}. Different root systems sometimes
give the same algebra after semisimplification. Also, at small
primes some paths used for recognition disappear. We remove the
repetitions, construct the additional factor at $29$, and then
check the shortened lists directly.
\subsection{Principal images}
By Proposition~\ref{cons:principalallmodules} every nonzero principal
image is simple and linearly reductive.
We explain why the ranks in the list give exactly one representative
of each nonzero principal image, cf.\ \cite[Proposition~4.3.2]{CEN}.
Write the type for its image. When $h=p-1$, reflection of the
exponents about $h/2$ gives zero by \eqref{cons:folding}.
Otherwise principal restriction of the defining modules gives
\[
 A_r=\slie(L_{r+1}),\quad B_r=\so(L_{2r+1}),\quad
 C_r=\mathfrak{sp}(L_{2r}),\quad D_r=\so(\one\oplus L_{2r-1}).
\]
Tensoring by the odd line interchanges symmetric and alternating
forms and negates the trace on the same endomorphism algebra.
Thus $A_r\simeq A_{p-2-r}$ and $C_r\simeq B_{(p-1)/2-r}$.
Use also $B_1=C_1=A_1$, $B_2=C_2$ and $D_3=A_3$.

Among the retained types, $L_5$ detects $A_r$ for $r\ge2$,
with last label $2r+1$.
The $B_r,C_r$ chain $L_3,L_7,\ldots,L_{4r-1}$ determines $r$.
For $r\ge3$ the invariant \eqref{tech:eq:l7chainparameter}
takes the values $\Psi((2r+1)^2),\Psi((2r)^2)$, distinct unless
$p=4r+1$, where we retain $B_r$. Type $D_d$ adds $L_{2d-1}$ to the chain
of length $r=\min(d-1,(p+1)/2-d)$. This extra label is recoverable.
It repeats a term, is $1\bmod4$, or lies beyond the next term,
since $p-2r=4r+3$ would give $3\mid p$.

By \eqref{cons:folding} and uniqueness of the simple based
brackets of length at most two \cite[Theorems~4.6 and~4.7]{Newton},
the exceptional coincidences are
\[
 G_2=A_1\ (11),\qquad G_2=D_6\ (13),\qquad
 F_4=D_8\ (17),\qquad F_4=G_2\ (19).
\]
Among retained classical types only $A_1$ and, when present,
the terminal $D_{(p-1)/2}$ lack both $L_5,L_7$. Set these aside.
Among the remaining types without $L_5,L_7$, only $E_6$ has $L_9$.
After removing it, among types with $L_{11}$, $G_2$ lacks $L_{15}$,
$F_4$ has $L_{15}$ but lacks $L_{19}$, and $E_7$ has both.
Without $L_{11}$ there is at most one further case at each prime, namely $E_7$ at $23$,
$\mathcal N_{29}$ at $29$, or $E_8$ at $p\ge37$.
Each has a label strictly between $3$ and $p-2$.

\subsection{Newton's extra factor}\label{sec:newtonexample}
At $29$ the principal $E_8$ construction is unavailable.
Instead Newton's subregular $E_8(a_1)$ algebra is
$\mathcal N_{29}=L_3\oplus L_{15}\oplus L_{27}\subset\g_{29}(E_7)$
\cite[Theorem~3.7(5) and Remark~3.8]{Newton}.
By Corollary~\ref{cor:subalgebras} this algebra is simple and
every finite internal module is semisimple. Conversely every simple linearly
reductive bracket on this object is based, hence is Newton's
by \cite[Theorem~5.1(7)]{Newton}.

Here is a direct check of closure. The highest weights of principal
$E_7$ are $2,10,14,18,26$ by \eqref{cons:folding}.
Normalize all five multiplicity forms to one. The coefficients
$b_{acs}$ of $P_s^{ac}$ are symmetric in all three indices by
adjunction and the interchange sign. Put $\kappa_a=(a+2)/4$.
The commutator on weights $(a,a,14)$ with output $14$ gives
\[
 2\sum_s\alpha(a,a,r;14,14;s)b_{a,14,s}^2
   =\delta_{r,2}\kappa_a\kappa_{14},
 \qquad a=10,14,18,26,\quad r=2,6,
\]
omitting $(26,6)$. The right side at $r=6$ vanishes since
weight $6$ is absent. Insert $b_{14,14,2}=\kappa_{14}$.
Order rows by $(a,r)$ and columns $b_{a,14,s}^2$ by
\[
 (a,s)=(10,10),(10,14),(10,18),(14,14),(14,18),(14,26),(18,18).
\]
The determinant is $1$ and the solution is $(24,0,5,25,0,13,9)$.
By symmetry the second and fifth entries say exactly that the
bracket of $L_{15}$ with itself misses $L_{11}$ and $L_{19}$.
Fusion gives closure for the other pairs.

For comparison with \cite[\S5.9(8)]{Newton}, return to dimension labels.
Use $[\, ,\,]_{ij}^k=\beta_{ij}^k P_{k-1}^{i-1,j-1}$.
Over $\mathbb F_{29}$ the nonzero entries with $i\le j$ are
{\small\[
\begin{array}{c|rrrrrrrr}
(i,j;k)&(3,3;3)&(3,15;15)&(3,27;27)&
(15,15;3)&(15,15;15)&(15,15;27)&(15,27;15)&(27,27;3)\\ \hline
\beta_{ij}^{k}&1&4&7&28&1&4&1&5.
\end{array}
\]}
The reversed entries satisfy
$\beta_{ji}^k=-(-1)^{(i+j-k-1)/2}\beta_{ij}^k$.
All omitted entries vanish.
Indeed choosing basis vectors of norms $7,9$ at $15,27$ changes the
squares of $\beta_{15,15}^{15},\beta_{15,27}^{15}$ to
$7\cdot25=9\cdot13=1$ in $k$. Independent signs give both
coefficients $1$. Adjunction gives the moments $4\cdot7=28$,
$7\cdot9=5$ and $\beta_{15,15}^{27}=7/9=4$.

\subsection{The boundary primes}\label{sec:boundaryguide}\label{app:boundary}

Here is a direct recovery of \cite[Corollary~4.30]{ACEOPSVer}.
If $L_5$ or $L_7$ occurs, use Theorem~\ref{thm:classicalsector}.
Otherwise at $5,7$ only the anchor remains. At $11$ the only
additional label is $9$, with $m_9\le m_3=1$ by
\eqref{tech:eq:cyclotomicbounds} at $s=5$. At $13$ the same test
gives $m_9\le m_7=0$, and $s=6$ gives $m_{11}\le m_3=1$.
Thus at either prime the only possible addition is $L_{p-2}$,
which gives $D_{(p-1)/2}$ by \cite[Theorem~4.7]{Newton}.
This gives respectively $1,2,7,10$ simple factors.

Suppose $17\le p\le37$ and $m_5=m_7=0$. Write $\g=K\oplus M$
for the positive and negative parts of the canonical involution.
Thus $K$ is simple linearly reductive, with labels $3\bmod4$.
If $M\ne0$, it is simple orthogonal and its $K$-action
determines the extension by Theorem~\ref{tech:thm:canonicalinvolution}
and Corollary~\ref{tech:cor:symmetricextensionuniqueness}.
Moreover $\dim M\ne0$ in $k$. Indeed the unit occurs exactly
once in $M^*\otimes M$ in the semisimple category of $K$-modules.
Evaluation and coevaluation therefore pair nontrivially, as in
Proposition~\ref{prop:trace}.
Write $\Phi_s$ for the bound \eqref{tech:eq:cyclotomicbounds}.
We identify simple based algebras of lengths two and three throughout
by \cite[Theorems~4.7 and~5.1]{Newton}.

\begin{lemma}[Terminal pairing]\label{tech:prop:uniformterminalmodules}
We have $m_{p-2}\le1$, $m_{p-4}=0$. If $m_{p-2}=1$, then
$m_i=m_{p+1-i}$ for $3<i<p-2$ odd.
\end{lemma}
\begin{proof}
Taking $s=(p-1)/2,(p-3)/2$ bounds the two multiplicities by
$m_3,m_7$ respectively. Suppose now that $m_{p-2}=1$.
Since $\Lambda^2L_{p-2}=L_3$ and no nonzero abelian subalgebra
exists, $L_{p-2}$ generates a copy $T=L_3\oplus L_{p-2}$ of the
terminal algebra. On $T^\perp$ its terminal
constituent sends $L_i$ only to $L_{p+1-i}$, since fusion permits
just $p\pm1-i$ and $p-1-i$ has the wrong sign. The multiplicity
map is injective. A line in its kernel would be killed by the
generator and hence by the anchor. Apply this in both directions.
\end{proof}

\proofstep{Without $L_{11}$.}
Write $T$ for the terminal isomorphism type. By
Theorem~\ref{tech:thm:no11dimension} each of $K,\g$ is the
anchor, $T$, or of dimension $248$ in $k$.
If $K=\s$ and $M\ne0$, every simple object summand of $M$ is
stable under the anchor by naturality. Hence $M=L_i$ for one
label $i$. Now $H=\dim K=3$ in \eqref{cons:fixed-dimension}
gives $(d-1)(d-8)=0$. Since $d=3+i$ in $k$, we have
$i=p-2$ or $i=5$. The latter is excluded, so $\g=T$.

If $K$ is neither $\s$ nor $T$, neither is $\g$, so
$\dim K=\dim\g$ and $M=0$. If $K=T$ and $M\ne0$,
substitution of $H=1,d=248$ in
\eqref{cons:fixed-dimension} gives $2^2\cdot5\cdot7^2\cdot11\cdot17=0$.
Hence $p=17$, where $M$ can contain only $L_9$, once by $\Phi_5$,
and $\g=E_6$.

It remains to find $K$ of dimension $248$ distinct from $\s,T$.
At $17,19$ the only possible positive label beyond $3$, with $7,11$
absent, is $15$. It is terminal at $17$ and forbidden at $19$
since it equals $p-4$. At $31$, $248=0$ in
$k$ contradicts Proposition~\ref{prop:trace}.
At $23$ only $L_{15}$ can be added, once by
Proposition~\ref{tech:prop:firstpositivelabels}, giving $E_7$.
At $29$ Theorem~\ref{tech:thm:no11no15dimension} requires $L_{15}$.
Now $\Phi_8$ gives $m_{15}\le m_{27}\le1$, and terminal pairing
excludes $19,23$, giving $\mathcal N_{29}$
(Section~\ref{sec:newtonexample}).

At $37$ write $(a,b,c,e,f,z)$ for the multiplicities of
$15,19,23,27,31,35$ in $K$. The five bounds $\Phi_{16},\Phi_{14},\Phi_{10},
\Phi_8,\Phi_{12}$ on $K$ give
\[
 f=0,\quad e\le b,\quad b\le a+z,\quad a\le e,\quad c\le1+e.
\]
If $z=1$, terminal pairing forces $e=0,c=a$, whence $a=c=0$.
The remaining dimensions $1,20$ differ from $248=26$ in $k$.
Otherwise $a=b=e\le1$ by Proposition~\ref{tech:prop:firstpositivelabels}.
For $a=1$ the three choices of $c$ give $27,13,36$. Thus $a=0,c=1$,
giving the folded $E_8=L_3\oplus L_{23}$ independently of the
large-prime $E_8$ argument.

\proofstep{With $L_{11}$.}
Theorem~\ref{cor:uniforml11sector} applies from $29$ on.
At $17,19,23$ we have $m_{11}=1$ by
Proposition~\ref{tech:prop:firstpositivelabels}.
At $17$ pairing $11$ with $7$ excludes $15$, and $\Phi_5$ gives
$m_9\le m_5+m_{15}=0$, leaving $G_2$. At $19$ we have $K=G_2$.
At $23$ we can also have $15$. Let $U$ be a unit vector at $11$,
$f=[U,U]_{15}$ and $R$ the action of $U$ on $M_{15}$.
Only weights $10,14$ occur on these return paths in $K$. Rows $2,6$ of
the commutator identity on weights $(10,10,14,14)$ give
\[
 \begin{pmatrix}9&8\\20&1\end{pmatrix}
 \binom{ff^*}{R^2}=\binom{12I}{0},
 \qquad ff^*=15I.
\]
Hence $m_{15}\le1$ and $U$ generates $K$, which is $G_2$ or $F_4$.

Suppose $M\ne0$. For $N=\dim M$, $H=\dim K$, substitution of
$d=H+N$ in \eqref{cons:fixed-dimension} gives
$3N^2+(6-5H)N+2H^2-16H=0$.
At $19$ we get $N=7,8$. Without $17$, only $9,13$ are available,
each at most once by Proposition~\ref{tech:prop:firstpositivelabels}
and $\Phi_7$. No subset has the required residue. With $17$,
pairing gives $m_9=m_{11}=1$ and $m_{13}=m_7=0$, so
$M=L_9\oplus L_{17}$. At $23$ there is no root
over $G_2$, and $N=3,5$ over $F_4$. Here $\Phi_7$ excludes $13$,
so pairing excludes $21$. By $\Phi_5,\Phi_9$ we have
$m_9\le m_{17}\le m_{11}=1$, again forcing $M=L_9\oplus L_{17}$.

To see uniqueness fix the identified $K$ and a unit vector $U$
in its $L_{11}$ line, using the form normalized on the anchor.
Any extension with this normalization restricts to the same
form on $K$ by simplicity. The equation $[U,U]_{11}=aU$ fixes $a$. In unit multiplicity
bases the action of $U$ on $M$ has diagonal entries $x,y$ and
common off-diagonal entry $z\ne0$ by adjunction and simplicity.
Use $2\alpha(10,10,r;c,d;s)$ from \eqref{tech:eq:recoupling}
as in the preceding matrix. Rows $(c,d,r)=(8,8,6),(8,16,10)$
through $s=8,16$ give
\[
 \begin{array}{c|cc}
 19&x^2+13z^2=0& a=16x\\
 23&9x^2+12z^2=0& a=7y .
 \end{array}
\]
The $y$-channel is absent at $19$. At $23$ row $(8,8,10)$
gives $ax=17x^2$. Thus $x\ne0$ and $x,y,z^2$ are fixed.
Negating one summand absorbs the sign of $z$. Since $U$
generates, this determines the action. The folded $E_6$
realizes both extensions.

\section{Completion of the classification}\label{cons:completion}

We can now return to the two questions of the introduction.
First we prove that every simple Lie factor occurs exactly once
in our list. We then substitute that list into the reduction,
which is the only step of the categorical argument that requires
exhaustion.
\begin{proof}[Proof of Theorem~\ref{thm:globalclassification}]
At $2$ the PBW property forces alternation since the bracket embeds
as a commutator. Apply Lemma~\ref{lem:ordinary}.
At $3$ use $\Ver_3=\mathrm{sVec}$.
PBW induction from the even part is finite and exact, since the odd
complement contributes an exterior algebra. As in
Proposition~\ref{prop:invariantless}, linear reductivity passes to
the even part, forcing it to vanish. The remaining algebra is abelian,
so the square-zero module in the proof of Lemma~\ref{lem:operadic}
excludes it unless zero.

For $p\ge5$ Lemma~\ref{lem:operadic} reduces us to a simple factor.
At $p\le37$ combine Theorem~\ref{thm:classicalsector} with
Section~\ref{sec:boundaryguide}. At $p\ge41$ follow the four rows
of Section~\ref{sec:proofmap}. Theorem~\ref{thm:classicalsector}
settles the first. When $m_5=m_7=0$, the first occurrence of $L_{11}$
or, in its absence, $L_{15}$ gives the exceptional possibilities
by Theorem~\ref{cor:uniforml11sector} and
Theorem~\ref{thm:uniforml15sector}. With neither present,
Theorem~\ref{tech:thm:no11no15dimension} gives $A_1$ or
$D_{(p-1)/2}$. Proposition~\ref{cons:principalallmodules} and
Section~\ref{cons:existenceboundary} establish existence and
distinctness, including Newton's example.

For two factors $\mathfrak b,\mathfrak c$, their actions commute.
Taking $\mathfrak b$-invariants preserves the $\mathfrak c$-action
and is exact on underlying objects by splitting upon restriction.
Then take $\mathfrak c$-invariants and apply $\Hom_{\Ver_p}(\one,-)$.
Thus the module unit is projective, so every module is projective
by rigidity. Induct for finite sums \cite[Corollary~4.30]{ACEOPSVer}.
Finally a simple ideal $I$ projects onto some summand $\mathfrak b$,
whence $[I,\mathfrak b]=[\mathfrak b,\mathfrak b]=\mathfrak b$,
so $I=\mathfrak b$. This gives uniqueness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cat:theorem}]
Return to the Harish--Chandra pair. In \eqref{cat:split},
Theorem~\ref{thm:globalclassification} now gives
$\mathfrak a=\bigoplus_Q\mathfrak b_Q^{\oplus n_Q}$.
This is where \cite[proof of Theorem~7.2, p.~50]{ACEOPSVer}
uses Corollary~4.30 of that paper. Each Lie isomorphism preserves
the unique anchor, and Proposition~\ref{cons:principalallmodules} identifies
the principal based categories. Theorem~\ref{cat:reduction} gives
\eqref{cat:formula} and its converse, with no Lie factors at $2,3$.
Apply this to the full tensor subcategory generated by any finite
direct sum and closed under subquotients. Conversely every exact
sequence lies in a common stage and the powers of each object
stay in one stage. Both properties pass to the filtered union.
\end{proof}

Proposition~\ref{cat:detector} applied at $29$ shows why $\mathcal B_*$
cannot be dropped, even allowing all principal types with $h_Q<p$.
Indeed those with $h_Q=p-1$ have zero Lie image and based category
$\mathrm{Vec}$, and the other images are already covered by our list.
This is Newton's obstruction \cite[Introduction, p.~2]{Newton}
to \cite[Conjecture~4.1]{CEO}.

\begin{corollary}\label{cor:globalcounts}
The number $N(p)$ of simple Lie factors equals $3(p-3)/2$ for
$p\ge37$. At smaller primes it is
\[
\begin{array}{c|rrrrrrrrrrr}
p&2&3&5&7&11&13&17&19&23&29&31\\\hline
N(p)&0&0&1&2&7&10&18&21&29&39&41 .
\end{array}
\]
\end{corollary}
\begin{proof}
Count the ranges in Section~\ref{sec:factorlist}. From $37$ on,
types $A,D$ contribute $p-5$ together, types $B,C$ contribute
$(p-9)/2$, and there are five exceptional images.
\end{proof}

\begin{corollary}\label{cor:length}
For $p\ge5$ the simple factors realize exactly the lengths
$1,\ldots,(p-3)/2$. All $m_i\le2$, with equality attained
from $11$ on. The first label above $3$ in the fixed algebra,
if present, has multiplicity one except at $L_7$ in $D_4$.
\end{corollary}
\begin{proof}
In \eqref{cons:folding} each exponent gives at most one
positive term. Only even-rank $D$ repeats an exponent and
only $D_4$ repeats the first fixed label above $3$. Indeed
the label $7$ in $D_r$ can cancel only if $2r-3\ge p-4$,
which forces the terminal rank. At all other ranks the repeated
exponent $r-1$ equals $3$ only for $D_4$.
The sole retained rank above $(p-3)/2$ is the terminal
$D_{(p-1)/2}$ of length two. Newton's object has three distinct
labels. Finally $A_r$ realizes each length $r$.
\end{proof}

\section{Categories without a tensor generator}\label{cat:global-section}

Separate presentations need not be compatible. Even a union of
cyclic grading groups can be divisible, as in
$\mathrm{Vec}_{\mathbb Q}=\bigcup_n \mathrm{Vec}_{(1/n!)\mathbb Z}$.
We keep one fiber functor throughout. Under restriction to a smaller
subcategory some simple Lie factors disappear. We will show that
the others map isomorphically, which lets us assemble a single product.

\begin{theorem}[Affine presentation]\label{cat:global}
Choose a family $(\mathfrak b_j)_{j\in J}$ of nonabelian simple
linearly reductive Lie algebras, empty at $2,3$. Let $\eta_j$
be the constraint obtained by exponentiating the anchor.
Form the product group, meaning the inverse limit over finite
subproducts, with its diagonal constraint
\[
 E=\prod_{j\in J}\exp(\mathfrak b_j),\qquad
 \eta_+=(\eta_j)_j:\pi(\D)\longrightarrow E .
\]
Let an ordinary linearly reductive affine group scheme $K$ act
by automorphisms of $E$ fixing $\eta_+$ over every base.
Without any generation hypothesis the semisimple symmetric tensor
categories of moderate growth are precisely the categories
$\mathcal A_\D(E\rtimes K,\eta_+)$ so obtained, with the following
optional change of symmetry. For odd $p$ choose $z\in Z(K)(k)$
with $z^2=1$ acting trivially on $E$ and change the symmetry
by the eigenspace grading of $z$.
\end{theorem}

\begin{proof}
\emph{Keeping the finite stages compatible.}\enspace
We use the Harish--Chandra equivalence only at finite type. The
passage to an inverse limit rests on the behavior of the simple
ideals under restriction.
Restrict $F:\C\to\Ver_p$ from \cite[Theorem~7.13]{CEOFrob} to the
finitely generated full tensor subcategories $\C_i$. Their groups
$G_i$ have limit $G=\Aut^\otimes(F)$. For $\C_i\subseteq\C_l$ the
coordinate map is injective, since the coend
\cite[Section~4.1.1]{CEOInc} retains precisely the summands
$F(S)^*\otimes F(S)$ indexed by simples $S$ in $\C_i$.

The splitting $G_i=E_i\rtimes K_i$ used in Theorem~\ref{cat:reduction},
with $K_i$ classical and $E_i=\exp(\mathfrak a_i)$, is functorial.
Indeed $K_l$ maps into $K_i$, and $E_l\to K_i$ is trivial since
its differential vanishes and $\mathfrak a_l$ generates
$U(\mathfrak a_l)$. At $2,3$ take $E_i=1$. Thus the coordinate map
is a tensor product, injective on each factor by inserting the unit
in the other. Every finite representation
of $K=\varprojlim K_i$ descends to some $K_i$ by its matrix
coefficients, proving linear reductivity.

Dually $U(\mathfrak a_l)\to U(\mathfrak a_i)$ is surjective.
So is $\mathfrak a_l\to\mathfrak a_i$. Otherwise the map would
factor through the enveloping algebra of a proper subalgebra,
whose inclusion is strict by PBW on the split underlying inclusion.
Each nonzero image of a simple ideal is a simple ideal, hence
a target summand by bracketing with any summand onto which it
projects nontrivially. Two sources cannot cover the same summand
since they commute. Thus the map of groups from stage $l$ to
stage $i$ gives an injection of factor sets from $i$ to $l$.
These injections compose and give a directed union $J$.
Identify each factor with one chosen occurrence via a common
later stage. Functoriality makes the identification independent of
that stage, and uniqueness preserves the anchor. Thus
$G=E\rtimes K$ with constraint $\eta_+$ on $\pi(\D)$. At each stage
$K_i^\circ$ centralizes $E_i$ and the component representatives
fix the constraint, so $K$ fixes $\eta_+$. Each
projection $E\to E_i$ is $K$-equivariant with action through
$K_i/K_i^\circ$. In odd characteristic the central parity point
belongs to $K(k)$ since $E(k)=1$, giving the stated symmetry.

\proofstep{The converse.}
Fixing $\eta_+$ makes it a constraint on the semidirect product.
The coordinate algebra of $E$ is the directed union of those of
its finite subproducts. The matrix coefficients of any finite
module therefore lie in one such subalgebra. A short exact
sequence uses a common finite stage, so finite $E$-modules
are semisimple. We need no stability of that stage under $K$.
For $E\rtimes K$-modules $U,V$, the intertwining equations defining
$\Hom_E(U,V)$ commute with base extension, hence cut out a rational
$K$-submodule by the semidirect product law. Thus
$\Hom_{E\rtimes K}(U,V)=\Hom_E(U,V)^K$ is exact in $V$ by
linear reductivity of $K$. Compatibility passes to summands and the
forgetful functor to $\D$ bounds growth as before.
\end{proof}

\begin{corollary}[Continuous equivariantization]\label{cat:continuous}
Let $A$ be abelian with $p$-primary torsion and let $\Pi$ be a
profinite group all of whose finite continuous quotients have
order prime to $p$. Use the family from Theorem~\ref{cat:global}.
Equivalently, before the optional sign change, take
\[
 \left(\mathrm{Vec}_A\boxtimes
 \mathop{\boxtimes}_{j\in J}\mathcal B(\mathfrak b_j)\right)^\Pi .
\]
The Deligne product has finite support. Use one action in which
the identity acts by the identity functor with identity unit
constraints. Require a directed exhaustion by invariant subproducts
with finitely generated $A_i\subseteq A$ and finite $J_i\subseteq J$.
On each, the functors, tensor structures and composition maps must
descend to a common finite continuous quotient of $\Pi$.
The equivariance maps of an object must descend after possibly
passing to a larger finite quotient.

A tensor generator exists exactly when $A$ is finitely generated
and $J,\Pi$ are finite. Fusion requires in addition that $A$ be finite.
\end{corollary}

\begin{proof}
In the construction above write $1\to D(A)\to K\to\Pi\to1$
by \cite[Lemma~8.19]{CEOFrob}, regarding $\Pi$ as the inverse
limit of its finite constant quotient schemes. The group $D(A)$
is connected. Indeed an idempotent of $k[A]$ already lies in
$k[A']$ for a finitely generated subgroup $A'$. The corresponding
$D(A')$ is a product of a torus and connected finite diagonalizable
groups. Hence $D(A)$ acts trivially on each $E_i$.
Thus $H=E\times D(A)$ is normal in $G$ with quotient $\Pi$.
Finite support identifies its compatible
category with the product inside the parentheses.

We need a section $s:\Pi\to K$ of schemes normalized at $1$.
To construct one, grade $S=\mathcal O(K)$ by $A$ via right
translation by $D(A)$. The base ring $R=\mathcal O(\Pi)$ consists
of locally constant functions.
The identities $S_0=R$ and $S_aS_{-a}=R$ can be checked after
faithfully flat base change to $K$, where the torsor is trivial.
In a finite expression
$1=\sum x_i y_i$ of degrees $a,-a$, patch the $x_i$ on a clopen
partition where the corresponding products are invertible.
This gives a unit of degree $a$. Homogeneous units thus surject
onto $A$ with divisible kernel $R^\times$ by pointwise extraction
of roots on finite quotients. Divisible abelian groups are injective,
so multiplicative lifts give $S\simeq R[A]$ as graded $R$-algebras.
Evaluating at $1\in D(A)$ gives a section. Translate it by the
inverse of its value at the identity to normalize it.

Conjugation by $s$ and the cocycle
$s_\gamma s_\delta s_{\gamma\delta}^{-1}\in D(A)$ give descent
as in the proof of Theorem~\ref{cat:reduction}, since
$H\times\Pi\simeq G$ as schemes.
Every character of $D(A)$ has finite orbit and varies locally
constantly under conjugation, since its transform in $R[A]$
specializes to a group-like element of $k[A]$, necessarily a
basis element by comparing coproducts. Finite orbits generate the required
invariant $A_i$. On generators, both conjugation and cocycle
evaluations factor through a common finite quotient, as does
the action on $E_i$. Equivariance matrices are regular on $\Pi$
exactly when locally constant. This gives continuity.

Conversely, index the stages by an invariant subproduct and a
finite quotient. Any two stages admit a common refinement by
enlarging the subproduct and intersecting the open kernels,
including that of the action on the larger subproduct.
The resulting equivariantizations form a directed union of full
tensor subcategories closed under summands. Apply
Theorem~\ref{cat:reduction} at each stage. A generator forces one
stage to equal the whole. The regular representations of finite
quotients of $\Pi$ on sums of units separate points, so the
quotient at this stage must be $\Pi$ itself.
Now every object of the underlying product is a summand of the
restriction of its induction. Thus the stage contains every grade
and factor. Indeed no $\mathcal B(\mathfrak b_j)$ is trivial,
since its forgetful functor reconstructs $\exp(\mathfrak b_j)\ne1$.
In the fusion case the restrictions of finitely many simples must
therefore cover all grades. Conversely finite equivariantization
preserves finite generation and fusion by induction and averaging.
\end{proof}

\section{Dimension and growth bounds}\label{cat:bounds}
The classification also bounds the size of a group in terms
of a faithful representation. After semisimplification we can
apply this estimate to the tensor powers of a single object.
We give the precise forms of the bounds related to
\cite[Conjectures~1.2--1.4]{CEO}.

As in Section~\ref{cat:recon}, linear reductivity concerns all finite
representations.
When a constraint is given, this is equivalent by
\eqref{cat:tannaka} to semisimplicity of the compatible ones.
An adjoint module is simple if $\operatorname{Lie}G$ is simple
under conjugation. This allows the group $\mu_p$ of $p$th roots
of unity, excluded from the definition of a simple group in
\cite[\S1.4]{CEO}. A group has height one here if it is finite and the
dual of its coordinate Hopf algebra is generated by primitives.
\begin{corollary}\label{cat:quantitative}
Let $M=\max_{1\le i<p}\FPdim L_i$. For a connected linearly
reductive affine group scheme $G$ of finite type in $\Ver_p$
with simple adjoint module,
$\FPdim\operatorname{Lie}G\le\max(1,M^2-1)$.
For every linearly reductive affine group scheme of finite type
acting faithfully on $Y$ we have
\[
 \FPdim\operatorname{Lie}G\le M\FPdim Y .
\]
Both bounds are sharp even in height one.
For every prime there is a constant $A_p$ with the following
property. For an object $V$ of any symmetric tensor category of
moderate growth, let $d_n$ count with multiplicity the
indecomposable summands of $V^{\otimes n}$ of
nonzero categorical dimension. Then $\delta=\lim_n d_n^{1/n}$ exists and
\[
 e^{-A_p\delta}\delta^n\le d_n\le\delta^n\qquad(n\ge1).
\]
The least constant $A_p$ valid for all such categories and
objects has order $p$ as $p\to\infty$.
\end{corollary}
\begin{proof}
\emph{Dimension of a simple adjoint module.}\enspace
Height one implies connectedness. Filter the dual Hopf algebra by
word length in primitives. A product of $r$ functions vanishing
at the identity annihilates all words of length less than $r$,
by the coproduct formula for primitives. Since the filtration
stabilizes, the augmentation ideal is nilpotent.
At $2,3$ the group is ordinary and $G^\circ=D(\Lambda)$ as in
Theorem~\ref{cat:reduction}. For connected $G$ a simple adjoint
module has dimension one. The weights of a faithful representation
generate $\Lambda$, bounding $\dim_{\mathbb F_p}\Lambda/p\Lambda$
by $\FPdim Y$. Both bounds are attained by $\mu_p$.

For $p\ge5$ write $H=G^\circ=D(\Lambda)\times\prod_{j=1}^r
\exp(\mathfrak b_j)$ by \eqref{cat:split}. Each simple Lie factor
and each classical line is $H$-stable. Write $q=2\cos(\pi/p)$,
$m=(p-1)/2$ and $[i]=\FPdim L_i=\sin(i\pi/p)/\sin(\pi/p)$.
Then $[m]=M=(2-q)^{-1/2}$ and $\slie(L_m)$ contains
every odd label from $3$ through $p-2$ once by fusion.
Only an even-rank $D_r$ can have a double label $i=2r-1$.
Then $7\le i\le p-4$ and both neighbors $i\pm2$ are missing.
Their dimensions sum to $2\cos(2\pi/p)[i]>[i]$ since $p\ge11$.
This proves the first bound.

\proofstep{A faithful representation.}
Set $d=\FPdim Y$ and $x_j=\sqrt{1+\FPdim\mathfrak b_j}$
for each simple Lie factor. Thus $x_j\le M$ by the first bound.
By Lemma~\ref{cat:product} and \eqref{cat:tannaka}, full $H$-modules form
$\mathrm{Vec}_\Lambda\boxtimes
 \mathop{\boxtimes}_j\mathcal B(\mathfrak b_j)\boxtimes\Ver_p$.
For a simple summand $S$ of $Y|_H$, call an index active if its
based entry $V_j$ is nonunit. Number the active indices
$1,\ldots,t$ in decreasing order of $x_j$. Each corresponding
$\mathfrak b_j$ acts nontrivially, since a trivial based module
is a sum of units. Simplicity embeds $\mathfrak b_j$ in
$V_j\otimes V_j^*$ disjointly from the scalars. In particular
$\FPdim V_j\ge x_j$, so $\FPdim S\ge\prod_{j=1}^t x_j$.
Suppose $t\ge1$. The anchor gives $x_j^2\ge1+[3]=q^2$.
For $j>1$,
$x_j+1\le x_j^2\le x_1^2$ since $q\ge(1+\sqrt5)/2$. Hence
\[
 1+\sum_{j=1}^t(x_j^2-1)\le x_1^2\prod_{j>1}x_j\le M\FPdim S
\]
since $x_j^2-1\le x_1^2(x_j-1)$ for $j>1$ and
$1+\sum_{j>1}(x_j-1)\le\prod_{j>1}x_j$.
The bound by $M\FPdim S$ also holds
for $t=0$. Sum over $S$ with multiplicity. Faithfulness detects
all factors and the weights generate $\Lambda$, so their number
bounds $\dim\operatorname{Lie}D(\Lambda)
=\dim_{\mathbb F_p}\Lambda/p\Lambda$. This proves the second bound.
For the growth estimate let $\ell_j=\ell(\mathfrak b_j)$.
The distances $\min(i,p-i)$ of its labels are at least two.
Only odd labels occur, and at most one value repeats, twice,
by Corollary~\ref{cor:length} and the exponent lists.
Thus the $k$th smallest distance is at least $k$.
Since $[i]\ge\frac12\min(i,p-i)$, we obtain
$\FPdim\mathfrak b_j\ge\ell_j(\ell_j+1)/4$, so $\ell_j\le2x_j$.
On each $S$ the active lengths sum to at most
$2\sum x_j\le2tq^{1-t}\FPdim S\le(4/q)\FPdim S$.
Indeed $tq^{1-t}$ is largest at $t=2$. Hence $\sum_j\ell_j\le4d/q$.

\proofstep{Sharpness.}
Choose the odd label $u$ among $m,p-m$, so $[u]=M$.
Take $\exp(\slie(L_u))$ alone and then
$\mu_p\times\exp(\slie(L_u))\subset\mathrm{GL}(L_u)$.
The latter has classical scalars $\mu_p$ and full Lie algebra
$\mathfrak{gl}(L_u)=\one\oplus\slie(L_u)$ since $p\nmid u$,
giving a closed subgroup by \cite[Corollary~7.18]{VenkateshHC}.
The anchor makes $L_u$ compatible. Both groups have height one.
Their dual Hopf algebras are generated by primitives, using the
function $i\mapsto i$ on $\mathbb Z/p$ for the $\mu_p$ factor.
Their Lie dimensions are respectively $M^2-1$ and $M^2$.

\proofstep{From tensor powers to simple modules.}
Pass to the semisimplification and take the full tensor subcategory
generated by the image $X$ of $V$. Then $d_n=\ell(X^{\otimes n})$.
Indeed the trace radical is a tensor ideal by partial trace.
Nilpotents have trace zero by cyclically factoring through the
image and inducting on nilpotence index. Between nonisomorphic
indecomposables every composition back lies in the radical of
the local endomorphism ring, with residue field $k$. Thus exactly
the indecomposables of nonzero dimension survive, as simples.
Lengths can only decrease, preserving moderate growth.

If $X=0$, all $d_n$ vanish. Otherwise $d_{n+r}\ge d_nd_r$
by semisimplicity, so $\delta=\sup_n d_n^{1/n}$ by Fekete's lemma.
At $2,3$ the lower bound is \cite[Proposition~3.1 and Theorem~3.2]{CEO}.
For $p\ge5$ reconstruct with $Y=F(X)$
and $d=\FPdim Y$. This representation is faithful by the generator
argument in Theorem~\ref{cat:reduction}. It suffices to prove
$\FPdim F(W)\le e^{A_pd}$ for every simple $W$ in this category.
Then $d_n\le d^n\le e^{A_pd}d_n$ by adding dimensions. Taking
$n$-th roots gives $\delta=d$ and the claimed bound.

\proofstep{Bounding a simple module.}
First we bound the contribution from components. We can work with
a finite subgroup even when the component extension does not split.
Write $H=G^\circ$, $\Gamma=G/H$ and $\mathfrak a=\bigoplus_j\mathfrak b_j$.
A finite $P\subset G(k)$ of order prime to $p$ surjects onto $\Gamma$.
Indeed $H(k)=D(\Lambda)(k)$ is a product of copies of $k^\times$.
Put $h=|\Gamma|$ and $b_\gamma=\prod_\nu c_{\gamma,\nu}$ in
the notation of Lemma~\ref{cat:descent}. Multiplying the cocycle
identity over $\nu$ gives
$c_{\gamma,\delta}^h b_{\gamma\delta}=\alpha_\gamma(b_\delta)b_\gamma$.
Divide each lift $s_\gamma$ by an $h$-th root of $b_\gamma$ on the
left, taking the root $1$ at the identity. The new cocycle takes
values in $H(k)[h]$. This finite subgroup and the new lifts
generate the desired $P$.

The action of $P$ on $\bigoplus_i\Hom(L_i,Y)$ is faithful of
degree at most $d$. By Robinson's bound in the form
\cite[Theorem~3.5]{CEO}, see \cite[Corollary~1.5]{RobinsonJordan},
there is an abelian subgroup $B\subset P$ of index at most $J_p^d$
with $J_p=12p$ for $p\ge5$. Let $B_0$ be the kernel of its permutation
action on the $D(\Lambda)$-weights of $Y$. The weights form a
$P$-set because $D(\Lambda)=H_{\mathrm{cl}}$ is preserved by
conjugation. On each orbit of size $s$ the abelian group $B$
acts through a quotient of order $s$. Thus $[B:B_0]\le2^d$ by
multiplying $s\le 2^s$ over the orbits. Since the weights generate
$\Lambda$, $B_0$ centralizes $D(\Lambda)$ as a group scheme.

The commuting groups $B_0$ and $D(\Lambda)$ admit a common
eigenline in some nonzero multiplicity space $\Hom(L_i,F(W))$,
since $B_0$ is abelian of order prime to $p$.
Choose the corresponding copy of $L_i$. Its $P$-translates span a
$D(\Lambda)$-stable object of dimension at most $M[P:B_0]$.
Applying $U(\mathfrak a)$ gives the $H$-span since the factors
of $H$ commute. It remains $P$-stable by normality of $H$,
hence $G$-stable since $P$ meets every component. Thus we have
all of $F(W)$, since a submodule remains
compatible, so simplicity applies. For $i\ge2$ and $h=p-i$,
\cite[Propositions~2.4 and~6.1]{EOV} gives
$\FPdim S^a L_i=\prod_{r=1}^a[h-r+1]/[r]\le\binom ha$
for $0\le a\le h$, using $[i]=[p-i]$, symmetry in $a,h-a$ and
decrease of $\sin(x)/x$ on $(0,\pi)$. Higher powers vanish.
Thus $\FPdim S(L_i)\le2^{p-i}$ and PBW gives
\[
 \FPdim F(W)\le M(2J_p)^d\FPdim U(\mathfrak a)
             \le M(2J_p)^d 2^{4pd/q}.
\]
Since $d\ge1$, we can take
$A_p=\log M+\log(24p)+(4p/q)\log2=O(p)$.

\proofstep{Why linear growth in $p$ is necessary.}
For the reverse bound take $r=\lfloor p/4\rfloor$ for large $p$, and
$X=V\oplus V^*$ with $V$ natural in $\Ver_p(\SL_r)$.
Then $d=\FPdim X\le 2r$. The alcove has
$\binom{p-1}{r-1}\le 2^p$ weights and contains $\rho$,
the half-sum of positive roots. Each $\Lambda^jV$ for $1\le j<r$
is a summand of $V^{\otimes j}$ since $j<p$. Their highest weights
sum to $\rho$, so the tensor product has the tilting summand of
highest weight $\rho$ once. It survives since $2(r-1)<p$.
By the quantum Weyl formula \cite[proof of Proposition~6.1]{EOV},
its Frobenius--Perron dimension is
$\prod_{a<b\le r}2\cos((b-a)\pi/p)\ge 2^{r(r-1)/4}$.
Let $v$ be the vector of Frobenius--Perron dimensions of simples
in the subcategory generated by $X$. The fusion matrix of $X$ is
symmetric by self-duality and irreducible since every simple is
reached from the unit. After division by $d$, its Ces\`aro averages
of powers project orthogonally onto $\mathbb R v$, even if
the graph is bipartite. Applying this projection to the unit and
summing coordinates gives
\[
 \lim_{N\to\infty}\frac1N\sum_{n=1}^N\frac{d_n}{d^n}
 =\frac{\sum_s v_s}{\sum_s v_s^2}
 \le \frac{2^p}{\max_s v_s}.
\]
Here $v_{\one}=1$ and the limit is positive, so $\delta=d$.
The lower bound gives $e^{-A_pd}\le2^{p-r(r-1)/4}$. Since
$d\le2r$, for sufficiently large $p$ we obtain
\[
 A_p\ge\frac{\log2}{2r}\left(\frac{r(r-1)}4-p\right)=\Omega(p).
\]
\end{proof}

\end{document}